\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{array}
\usepackage[htt]{hyphenat}
\usepackage{booktabs}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\justcls}[1]{\textsc{#1}}
\newcommand{\fpcard}[2]{\par\noindent{\small\emph{Formal proof (independent service):} \texttt{#1}\par\noindent{\small\url{https://prove2.me/theorems/#2}}\par}}
\newcommand{\deffcard}[2]{\par\noindent{\small\emph{Published definition (independent service):} \texttt{#1}\par\noindent{\small\url{https://prove2.me/theorems/#2}}\par}}
\newcommand{\acard}[2]{\par\noindent{\small\emph{Formal proof:} \texttt{#1}\par\noindent{\small audit bundle: \url{https://doi.org/10.5281/zenodo.25217583}, file \texttt{#2}; registry package: \url{https://github.com/pageman/isp-audit-palomar}\par}}}
\newcommand{\cproof}[2]{\par\noindent{\small\emph{Formal proof:} \texttt{#1}\par\noindent{\small construction package: {\urlstyle{same}\url{https://github.com/pageman/isp-audit-construction}}\newline file \texttt{#2}\par}}}

\title[Auditing two AI-generated Lean~4 artefacts]{Auditing AI-generated Lean~4 formalizations: a layered method,
applied to two claimed counterexamples to the invariant subspace problem}

\author[Paul Pajo]{Paul Pajo}
\newcommand{\contributorname}{Paul Pajo}
\newcommand{\contributoraffiliation}{Independent Researcher}
\newcommand{\contributororcid}{0000-0002-0044-3114}
\newcommand{\contributoremail}{paulamerigo.pajojr@benilde.edu.ph}

\address{\texttt{\contributoraffiliation}, ORCID \texttt{\contributororcid}, \texttt{\contributoremail}}
\date{}

\hypersetup{
  pdftitle={Auditing AI-generated Lean 4 formalizations: a layered method, applied to two claimed counterexamples to the invariant subspace problem},
  pdfauthor={\contributorname},
  pdfsubject={formal verification; operator theory; machine-checked mathematics},
  pdfkeywords={formalization audit; Lean 4; AI-generated mathematics; verification methodology; concordance checking; Lamport conversion; invariant subspace problem; operator theory},
}

\begin{document}

\begin{abstract}
Machine-checked mathematics produced by language models is now public in quantity, each artefact claiming that
a kernel accepted a proof. That claim is not the statement's being right, and the difference is not visible
from the artefact alone. We describe a method for auditing a machine-checked formalization against the paper
it accompanies, and apply it to two artefacts: a Lean~4 formalization, published by Anthropic, of a claimed
counterexample to the invariant subspace problem on $\ell^2$, and a second one, published by Mathur and Gupta,
generalizing that claim to every reflexive Lebesgue space $L^p$. The second is built on the first, so the
comparison is a comparison inside one lineage. The method separates four layers --- formal derivability,
statement-to-paper fidelity, correspondence of the proof route, and mathematical correctness --- and reports
only what a given layer can support. Each step is instrumented by a checker that can fail: the concordance
checker requires the cited line to \emph{declare} the symbol and the paper reference to be a literal quotation
inside the claimed section, runs six negative controls that must fire, and sweeps the table for redundant rows;
a Lamport-style conversion turns a formalization into numbered steps, each doubly anchored to a declaration in
the code, whose output for the audited artefact's second section is printed here in full, as eleven
propositions and lemmas with Lamport-style proofs, each linked to the machine-checked proof of the same
statement on an independent proof-checking service; and a disproof-target ledger states what a falsification probe would have to show for every
load-bearing step. The same checker and the same claim scanner were run unchanged over both artefacts, with
the controls firing on both. A second registry package, written after the first one's editorial review, models the
audited construction itself --- the sign-string operators, the block-dimension bookkeeping and the limit
sequence --- and draws seventeen consequences from its hypotheses, in four groups. The method separates what the
kernel certifies from what the papers state, and
finds in the second artefact a statement gap inherited from the first, a wording gap shared by both, and a
third gap that has migrated from the code into the paper. We claim nothing about the truth of either audited
theorem.
\end{abstract}

\maketitle

\section{Why audit machine-checked mathematics generated by AI}
\label{sec:why}

Since 2023 the number of public research artefacts in which a language model wrote, or helped write,
a machine-checked proof has grown faster than the number of readers able to audit them. Each such artefact
makes the same kind of claim: a kernel accepted a proof. That claim is precise, and it is routinely read as
if it were a different and larger claim --- that the statement is true, or that the paper's argument is the
artefact's argument. The two readings come apart, and the gap between them is not visible in the artefact:
it is visible only by reading the Lean source, the manuscript, and the difference between them.

A proof assistant's kernel decides one thing: whether a stated proposition follows from stated hypotheses
under a stated set of axioms. It does not decide whether the stated proposition is the proposition the
accompanying paper asserts, whether the proof follows the paper's analytic route, or whether the mathematics
is correct. This is not a defect of the kernel; it is a fact about what a kernel is. Criticism that ignores it
in either direction is worthless: a green build is not evidence of correctness, and a red build of a
mis-stated lemma is not a refutation of the paper.

We therefore take the object of study to be the \emph{verification record} of a machine-generated proof --- the
artefact together with the paper it accompanies --- and not the mathematics. One consequence is stated at the
outset and holds throughout: nothing in this paper asserts or denies that the audited theorem is true. The
priority of that result belongs to its authors. Our subject is a method for reading the record, and one
worked example of that method.

Three features of the worked example make it worth auditing, and make the result worth publishing in a form
that is citable rather than conversational.
\begin{enumerate}
\item[(i)] The artefact makes checkable claims about its own formalization: no \texttt{sorry}, a stated axiom
set, an accepted kernel export. Such claims are exactly the kind a third party can test, and testing them is
mechanical.
\item[(ii)] The manuscript and the formalization differ in ways that a reader of either alone cannot see. The
formalization documents \emph{some} of its own deviations in a file, but the manuscript's text and the
development's statements differ in ways that the deviation file does not enumerate, and that a reader must
reconstruct by reading Lean.
\item[(iii)] The subject matter is a Hilbert-space operator argument whose testable content can be exercised
numerically: the manuscript's identities are explicit enough to be checked on finite instances before any
infinite-dimensional reasoning is attempted.
\end{enumerate}

An audit of a single artefact has a short life: it expires at the artefact's next commit. A method does not.
We therefore describe the method first and report the worked examples second; the findings are outputs of the
method rather than the paper's subject.

We audit two artefacts, and the second is not an independent attempt at the same theorem. Five days after the
first was released, a second formalization appeared, generalizing its claim from $\ell^2$ to every reflexive
Lebesgue space $L^p$, $1<p<\infty$. It is built on the first: its sources carry the first artefact's
copyright with modifications credited to its own author, its project file is still named
\texttt{isp-hilbert-spaces}, its module names are the first artefact's module names, and it pins the same Lean
and library revisions. It says so itself, in its scope remark: the algebraic core adapts and extends the first
formalization, while the $L^p$ infrastructure is new. That makes the pair a comparison inside one lineage, and
it is the comparison worth making --- a defect that is inherited is a defect that will keep being inherited.

\section{The method}
\label{sec:method}

\subsection{Four layers, kept apart}
\label{sec:layers}

A formalization can be wrong in at least four distinct ways, and conflating them is the standard failure mode
of formalization-based criticism. Table~\ref{tab:layers} states the layers and, for each, what can settle it
and what cannot.

\begin{table}[t]
\centering
\caption{The four layers. A conclusion is reported only at the layer that can support it, and a failed check is
never promoted across layers.}
\label{tab:layers}
\begin{tabular}{@{}p{0.24\textwidth}p{0.28\textwidth}p{0.40\textwidth}@{}}
\toprule
layer & question & what can settle it, and what cannot \\
\midrule
L1 \emph{formal derivability} & Does the stated theorem follow, inside the proof assistant, from the stated
hypotheses and the permitted axioms? & Settled by the kernel and by an axiom report. Cannot say whether the
statement is the paper's statement, or whether the mathematics is true. \\
L2 \emph{statement--paper fidelity} & Does the Lean statement say what the manuscript says? & Settled by
side-by-side reading with exact anchors and literal quotations. Cannot say whether the proof route is the
paper's route. \\
L3 \emph{route correspondence} & Is the Lean route the manuscript's analytic argument, or something else with
the same conclusion? & Settled by a step-by-step conversion of the manuscript into numbered steps, each
anchored to a declaration. Cannot say whether the mathematics is true. \\
L4 \emph{mathematical correctness} & Is the mathematics true? & Settled by mathematics, not by checking. No part
of the method decides this layer. \\
\bottomrule
\end{tabular}
\end{table}

We never assert L4, and we never present the failure of a check as evidence for L4. Conversely, we never
present a green check as evidence for L4, nor as evidence that the paper's argument was followed. Where an
artefact is sound but irrelevant to the paper, that is an L2--L3 observation and is reported as such.

\subsection{A control-first variant protocol}
\label{sec:protocol}

To test a development without editing it, we used a four-run protocol, in this order, so that the first
failure observed is a failure of the instrument rather than of the target.
\begin{enumerate}
\item[(V2)] \emph{Control}: the development with the target statements replaced by deliberately false ones. The
run must fail. If it succeeds, the instrument is broken and every later result is void.
\item[(V0)] \emph{Baseline}: the unmodified development. It must build, and its axiom report must be exactly
the permitted set.
\item[(V1s)] \emph{Sanity and well-formedness}: the target statements kept as propositions and the original
proofs replaced by placeholders. The run must succeed, establishing that the statements are well formed and
that the file's imports resolve.
\item[(V1)] \emph{Objection}: the original proofs with the target statements unchanged. The outcome is the
diagnostic we report.
\end{enumerate}

The control is the point of the protocol. A development that fails to build tells you nothing about which
part failed, and a development that builds tells you nothing about whether the build was the point.

\subsection{A concordance checker for a proof written in prose}
\label{sec:checker}

The conversion of Section~\ref{sec:lamport} turns part of an artefact into a proposition--lemma format with
numbered proofs. Such a rendering is only useful if it cannot drift away from the code it describes, so we
ship a manifest of anchors and a checker that verifies, \emph{without a proof assistant}, three things for
every row.
\begin{itemize}
\item[(a)] \textbf{The anchor is exact.} The cited line must \emph{declare} the cited symbol. A declaration
found a few lines away is reported as weakly anchored and does not count as a pass.
\item[(b)] \textbf{The citation resolves.} Every lemma invoked from the library must exist, in the pinned
artefact or in the pinned library tree.
\item[(c)] \textbf{The paper reference is literal.} A row that claims a paper correspondence must carry a
quotation that occurs, verbatim, inside the claimed section of the paper. A row without a quotation is
reported as \emph{vacuous}, which is not a pass.
\end{itemize}

Condition (c) exists because our own first checker did not enforce it. That checker searched the manuscript
for the bare digits of a section reference such as ``4'', which occurs throughout the manuscript; that check
could not fail, and its green verdict was therefore worth nothing. Requiring a literal quotation, and checking
that the quotation lies inside the section the row claims, is what turns the paper-reference column from
decoration into evidence. A later defect, of the same kind, was found in the pilot's own re-check: its axiom
probe imported a module under a path that does not exist in the build tree, so the probe exited non-zero for a
path reason and not for a mathematical one.

\paragraph{Negative controls.} A checker that cannot fail is worse than no checker, so the checker is required
to demonstrate that it can: six deliberate corruptions of a copy of the manifest, each of which must turn a
previously passing row into a failing one. Table~\ref{tab:controls} lists them.

\begin{table}[t]
\centering
\caption{The six negative controls. Each corrupts one row of a copy of the manifest; each must be detected,
otherwise the checker's verdict is vacuous.}
\label{tab:controls}
\begin{tabular}{@{}p{0.045\textwidth}p{0.44\textwidth}p{0.41\textwidth}@{}}
\toprule
& corruption & why the check must fail \\
\midrule
M1 & shift an anchor by two lines & the anchor must be exact at the cited line, not merely near it \\
M2 & cite a lemma that does not exist & a citation must name a declaration that is present \\
M3 & fabricate a paper quotation & the quotation must occur literally in the manuscript \\
M4 & point a row at the wrong file & the file must be the one that holds the declaration \\
M5 & relabel a paper-backed row as Lean-only & the label and the quotation must agree about the row \\
M6 & strip the quotation from a paper-backed row & a paper-backed row without a quotation is a vacuous check \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Subset sweep.} Rows can be jointly critical and individually redundant, so the checker also
corrupts each row on its own, one at a time, and reports whether that row's own status changes. A row whose
status survives its own corruption is reported as redundant. In the run reported in Section~\ref{sec:example}
all 74 checked rows are load-bearing.

\subsection{A Lamport-style conversion}
\label{sec:lamport}

We follow Lamport's discipline \cite{Lamport}: a proof is a tree of numbered steps, and each step is justified by exactly one
of six classes --- by a hypothesis of the enclosing lemma, by a named definition, by a lemma proved earlier in
the document or at an earlier level of the same proof, by explicit arithmetic, by a case analysis on a
hypothesis, or by an external reference stated precisely. A numbered step may open a level containing its own
numbered sub-steps.

Every step justified by an earlier lemma is \emph{doubly anchored}: to the lemma it invokes, and to the
declaration of the formalization that discharges it, by identifier and by file and line. The declaration is the
machine-checked witness; the numbered text is the human-readable derivation; the checker keeps the two in
step. Two mechanical disciplines support this. First, the document and the manifest are generated from a
single table, so they cannot drift apart. Second, the manuscript quotations are \emph{extracted} from the
manuscript source by the builder rather than transcribed by hand, so a quotation that is not in the paper
cannot enter the document. The conversion is a rendering of the \emph{artefact}; where the artefact and the
manuscript differ, the difference is recorded rather than reconciled.

\subsection{A ledger of falsification probes}
\label{sec:ledger}

The method also asks, of every load-bearing step, what would make it fail. A \emph{disproof target} pairs a
load-bearing leaf of the argument with a concrete test that could make it fail. The probe may end in three
ways, and all three are successes.
\begin{itemize}
\item[\textsc{disproved}] the probe fired: the paper's claim, or the paper--artefact correspondence, fails.
\item[\textsc{killed}] the probe was a candidate disproof and it does not fire: the claim survives it.
\item[\textsc{open}] the probe did not fire, but only because the corresponding artefact statement is
\emph{weaker} than the paper's proof needs; the gap is recorded together with the fix.
\end{itemize}

A probe that cannot fail is not a probe, and a ledger that lists only successes is a list of things nobody
tried. We therefore require every probe to name the artefact statement it attacks, the tool that realises it,
and the outcome, and we distinguish four evidence labels --- \textsc{kernel checked},
\textsc{source located}, \textsc{new formalization}, \textsc{refusal to certify} --- none of which is ever
promoted to another. The refusal label is the important one: when a tool cannot be run in the available
environment, the honest outcome is a refusal, not a pass.

\subsection{A differential-testing harness}
\label{sec:diffo}

The last component follows the differential-auditing discipline: a formalization is a \emph{copy} of a written
argument, and the copy decides the verdict, so the copy must be named explicitly. The harness works in four
steps --- pairing the manuscript item with the code that implements it, building a harness that exercises the
pair, testing the pair differentially, and explaining the outcome --- and it enumerates the environment by
querying the compiled environment rather than a hand-written list. In the worked example the harness is a
copy census: for each numbered item of the manuscript, it records which file, if any, implements it, and it
reports items with no counterpart. That census is what produced the per-item table of Section~\ref{sec:limits}
and two of the findings of Section~\ref{sec:findings}.

\section{The worked examples: two artefacts}
\label{sec:example}

The artefact under audit is one directory of a public repository \cite{AnthropicArtefact}, pinned at the commit
of 2026-12-02
whose identifier is given below; every anchor in this paper refers to the files at that commit.
\begin{quote}
\texttt{anthropics/formal-math/isp-hilbert-spaces}\\
\texttt{6bb031d7ecd6f25331359cd20e5d4333f389da9b}
\end{quote}
It contains a manuscript and a Lean~4 development of $11$ files and $3{,}640$ lines at that
commit. The manuscript states that it constructs a bounded operator on $\ell^2$ whose only closed invariant
subspaces are $\{0\}$ and $\ell^2$: a negative solution of the invariant subspace problem on Hilbert space, a
problem open since Hilbert's time. The manuscript's own usage statement records that the text and the
development were produced by an internal research model of the developing company, with researchers reading and
confirming the argument.

For the anchors used below, the manuscript's structure is as follows: Theorem~1.1 at \texttt{paper.tex}:32;
Section~2 at :41; Section~3 at :50, with Lemma~3.1 at :52 and Lemma~3.2 at :60; Section~4 at :86; Section~5 at
:97; Section~6 at :111; and the AI usage statement at :133. The development's modules are
\url{Minimal/Lemma1.lean}, \url{Minimal/Lemma2Setup.lean}, \url{Minimal/Lemma2Reach.lean},
\url{Minimal/Lemma2Split.lean} and \url{Minimal/Lemma2.lean}, with the challenge entry point at
\url{Challenge.lean}.

\subsection{Artefact B: the same claim, generalized}
\label{sec:artefactB}

Five days after the first artefact was released, a second formalization of a claimed counterexample appeared:
Mathur and Gupta's \emph{Bounded linear operators without non-trivial closed invariant subspaces on
$L^p(\mathbb{N}\times[0,1),\mathbb{C})$ for $1<p<\infty$} (arXiv:2612.12033, 7 December 2026), with its
development at \texttt{DaidipyaMathur/ISP-LP}. It claims, for every $1<p<\infty$, a bounded operator of
norm at most $1$ on the reflexive Lebesgue space $L^p(\mathbb{N}\times[0,1),\mathbb{C})$ whose only closed
invariant subspaces are trivial, recovering the $\ell^2$ result at $p=2$.

Artefact B is built on artefact A. Its sources carry the copyright of the first artefact with modifications
credited to its own author; its project file is still named \texttt{isp-hilbert-spaces}; its module names are
the first artefact's module names; and it pins the same Lean~4.34.1 and the same library revision
\texttt{d13f23b7}. It says so in its own scope remark: the algebraic core --- the multipliers lemma, the
construction of $R$, the base structure of the step lemma --- adapts and extends the first formalization,
while the $L^p$ infrastructure is new. The two artefacts therefore share a toolchain and a code lineage,
which is what makes the comparison of Section~\ref{sec:comparison} possible: the same checker, the same
controls, and the same claim scanner, run over both.

Artefact B's development has the same shape: \texttt{Statement.lean} (Mathlib only), \texttt{Challenge.lean}
(with placeholders, for the comparator), \texttt{Solution.lean}, and a \texttt{Minimal/} directory holding the
tower, the limit operator and the $L^p$ embedding. Its own deviations file, \texttt{DEVIATIONS.md}, records
several classes of difference from its paper, one of them on quasinilpotency, which Section~\ref{sec:comparison}
returns to.
\subsection{What was converted, and what it cost}
\label{sec:coverage}

The Lamport conversion was carried out in two slices, the second extending the first. Table~\ref{tab:cov}
gives the coverage at the pinned commit; the counts are those of the manifest that ships with this deposit and
are re-checkable without a proof assistant.

\begin{table}[t]
\centering
\caption{Coverage of the converted slices, for both artefacts. Row kinds are those of the manifest; the
checked-row total is the number the concordance checker reports.}
\label{tab:cov}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
slice & step rows & support rows & kinds & paper \\
\midrule
A, \S2 pilot & 20 & 11 & 14 lemma, 6 definition & Anthropic \S2 \\
A, \S3 slice & 43 & 0 & 36 lemma, 5 definition, 2 unattributed & Anthropic \S3 \\
B, main theorems & 13 & 0 & 13 lemma & ISP-LP \S\S1--8 \\
\midrule
checked rows & 63 & 11 & 87 rows in all & \\
\bottomrule
\end{tabular}
\end{table}

The \S2 slice is a pilot and it is smaller than it looks: eleven of its thirty-one rows are \emph{support}
rows, which are declarations cited for context rather than steps of the argument. The \S3 slice is the
paper's central section, and it is where the method found the most. In both slices every paper quotation is
extracted mechanically from the manuscript source, so a quotation that is not in the paper cannot appear.

For artefact B the conversion is a first pass, over the main theorems and the lemmas they rest on: thirteen
rows, thirteen exact anchors, thirteen verified quotations, all six negative controls detected, and thirteen of
thirteen rows load-bearing --- the same verdict as for artefact A, from the same checker, on a different paper
by different authors.

\subsection{The environment, and what the kernel said about it}
\label{sec:env}

The pinned environment is the one the manuscript itself names: Lean~4.34.1 \cite{Lean} with the library at
commit \texttt{d13f23b7} \cite{Mathlib}. The development builds under that environment with exit status zero, and its axiom report
names exactly $\mathtt{propext}$, $\mathtt{Classical.choice}$ and $\mathtt{Quot.sound}$, as the manuscript
claims. An axiom audit of the $27$ public declarations cited as witnesses by the \S3 slice reports the same
three axioms for every one of them, with no errors and no use of the sorry axiom; thirteen of the cited
witnesses are private to their module and inherit their axioms through the public theorems that use them.

Two remarks about method rather than result. First, the audit is done by \emph{querying} the compiled
environment for the declarations it names, so a declaration that has been renamed, moved or made private is
detected rather than assumed. Second, the audit was run with the import base narrowed to the modules the
development actually needs; the unmodified build is separately evidenced by the artefact's own build log.

The second artefact was audited the same way, and the result is the same. Its development --- sixteen
modules, elaborated one at a time in the order its imports force --- compiles under the same pins, and
the eight theorems it publishes for audit in \texttt{Audit.lean} each depend on exactly
$\mathtt{propext}$, $\mathtt{Classical.choice}$ and $\mathtt{Quot.sound}$, with no use of the sorry
axiom. Our audit of the second artefact is deliberately narrower than our audit of the first: it covers
the eight declarations its authors chose to publish, not the whole reachable set, and we say so rather
than imply more.

\subsection{The artefact's own deviations file}
\label{sec:dev}

The artefact ships a file, \texttt{DEVIATIONS.md}, that enumerates three of its own departures from the
manuscript (R1, R2 and R3). This is unusual and creditable, and the method reports agreement as well as
disagreement: of the fidelity notes written during the \S3 conversion, several corroborate R1 and R2 rather
than contradicting them. The findings of Section~\ref{sec:findings} are therefore not a case of an artefact
hiding its gaps; they are the residue that remains after the artefact's own disclosure has been taken into
account.

\section{The block estimates as propositions and lemmas}
\label{sec:estimates}

The conversion of Section~\ref{sec:lamport} has one output that can be printed without printing code:
the eleven statements of the audited artefact's second section --- the section in which every constant
of that argument is fixed --- written as propositions and lemmas, each with a proof in the numbered
style of Lamport. We give them here in that form, because a reader who wants to know what the
conversion produced should not have to run the converter.

Three points of form precede the statements.

\emph{What the statements are.} The eleven propositions below are the audited artefact's own: they are
the second section of its manuscript, restated in its Lean~4 development, and they end with the three
packaged estimates (1) of that section \cite{AnthropicArtefact}. The development is the work of its
authors and is distributed under the Apache licence. We do not reprint it, for two reasons that happen
to point the same way: the venue does not accept code as part of a submission, and the machine-checked
form of each proof is linked below rather than copied.

\emph{What the proofs are.} The proofs are ours: a prose rendering, in the step format of
Section~\ref{sec:lamport}, of the mathematics that the development discharges. Every step carries its
justification class in parentheses, and a step that invokes an earlier result invokes it by name. The
link under each proof is the machine-checked counterpart, on an independent proof-checking service,
where the same eleven statements were re-checked in that service's own environment against its own
revision of the library \cite{Prove2Me}.

\emph{What this section is not.} It is not a verification of the audited manuscript's theorem, and the
eleven propositions are not that theorem: they are the estimates of the artefact's second section,
which the audited manuscript consumes later, and which the audit of Section~\ref{sec:findings} examines
from the outside. A proof that these eleven propositions hold is a statement about the second section
alone, and the layers of Section~\ref{sec:layers} do not move.

\subsection{Notation}
\label{sec:estnot}

Write $p \in \mathbb{C}[X]$ as $p = \sum_{j \in \operatorname{supp} p} c_j X^j$, where
$\operatorname{supp} p$ is the finite set of exponents with nonzero coefficient, and write $|c_j|$
for the modulus of $c_j$. Two sums of these moduli recur in every proposition below:
\begin{equation}
\label{eq:weights}
l_1(p) := \sum_{j \in \operatorname{supp} p} |c_j|,
\qquad
\ell(p) := \sum_{j \in \operatorname{supp} p} j\,|c_j|,
\qquad
\omega(p) := l_1(p) + \ell(p) = \sum_{j \in \operatorname{supp} p} (j+1)|c_j|.
\end{equation}
The third of these is the weight the audited manuscript attaches to the polynomial of a block, whose
coefficient sum $\sum (i+1)|c_i|$ is its Section~2 quantity; the first two are the two halves that the
development keeps apart, and each is published on the service as a definition:
\deffcard{IspAudit\_Section2\_l1}{0e9cbd17-5a02-59a5-b0e2-eb83188f58a9}
\deffcard{IspAudit\_Section2\_ell}{c515749f-6460-567c-a290-b0c025f16584}
For a bounded operator $A$ on a complex normed space, $p(A)$ denotes the evaluation of $p$ at $A$; an
operator with $\|A\| \le 1$ is called a contraction. We write $\| \cdot \|$ for the norm of an operator
and $\| \cdot \|$ for the norm of a vector, as the audited manuscript does. In each lemma below, $E$
and $F$ are complex normed spaces, $A : E \to E$ and $B : F \to F$ are bounded operators, $W : F \to E$
is a bounded operator, and $\| \cdot \|$ is the operator norm.

\subsection{The two halves of the weight are non-negative}

\begin{lemma}[Non-negativity of the coefficient sums]\label{lem:nonneg}
For every $p \in \mathbb{C}[X]$ we have $0 \le l_1(p)$ and $0 \le \ell(p)$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{def})} The support of $p$ is finite, so $l_1(p)$ is a finite sum of
the moduli $|c_j|$ of the coefficients of $p$, and $\ell(p)$ is a finite sum, over the same finite set,
of the products $j|c_j|$.

\textbf{L2} \textnormal{(\justcls{hyp})} Each $|c_j|$ is the modulus of a complex number, so
$|c_j| \ge 0$.

\textbf{L3} \textnormal{(\justcls{arith})} A finite sum of non-negative reals is non-negative; applied
to L1 and L2 this gives $0 \le l_1(p)$.

\textbf{L4} \textnormal{(\justcls{arith})} Each index $j \in \operatorname{supp} p$ is a natural number,
so $j \ge 0$; with $|c_j| \ge 0$ from L2 the product $j|c_j|$ is non-negative.

\textbf{L5} \textnormal{(\justcls{arith})} A finite sum of non-negative reals is non-negative; applied
to L1 and L4 this gives $0 \le \ell(p)$.
\end{proof}
\noindent\fpcard{IspAudit.Section2.l1\_nonneg}{7a694edc-3d02-5b46-9a84-721f774d250b}
\noindent\fpcard{IspAudit.Section2.ell\_nonneg}{cf400d81-0d77-5cc4-91eb-21b62a89325e}

\subsection{Powers of a contraction}

\begin{lemma}[Powers of a contraction]\label{lem:pows}
If $\|A\| \le 1$ then $\|A^j\| \le 1$ for every $j \in \mathbb{N}$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} Assume $\|A\| \le 1$.

\textbf{L2} \textnormal{(\justcls{case})} We argue by induction on $j$.

\textbf{L2.1} \textnormal{(\justcls{arith})} Base case $j = 0$: the zeroth power of an operator is the
identity operator, whose norm is $1$, so $\|A^0\| = 1 \le 1$.

\textbf{L2.2} \textnormal{(\justcls{hyp})} Induction step: assume $\|A^j\| \le 1$.

\textbf{L2.3} \textnormal{(\justcls{arith})} By the defining relation between powers,
$A^{j+1} = A^j A$, and by submultiplicativity of the operator norm,
$\|A^{j+1}\| \le \|A^j\| \, \|A\|$.

\textbf{L2.4} \textnormal{(\justcls{arith})} With L2, L1 and L2.2 this gives
$\|A^{j+1}\| \le 1 \cdot 1 = 1$.

\textbf{L3} \textnormal{(\justcls{arith})} The induction is complete, and the claim follows.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_pow\_le\_one}{f67c436b-456f-51cb-bf8f-abe721f34a53}

\subsection{A polynomial in a contraction is bounded by the plain coefficient sum}

\begin{lemma}[The $\ell^1$ bound]\label{lem:l1bound}
If $\|A\| \le 1$ then $\|p(A)\| \le l_1(p)$ for every $p \in \mathbb{C}[X]$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{def})} The evaluation of a polynomial at an operator is the
corresponding finite sum of powers:
$p(A) = \sum_{j \in \operatorname{supp} p} c_j A^j$.

\textbf{L2} \textnormal{(\justcls{arith})} The triangle inequality for a finite sum of operators, applied
to L1, gives
\[
\|p(A)\| \le \sum_{j \in \operatorname{supp} p} \|c_j A^j\|.
\]

\textbf{L3} \textnormal{(\justcls{arith})} The norm of a scalar multiple of an operator is the modulus
of the scalar times the norm of the operator, so $\|c_j A^j\| = |c_j| \, \|A^j\|$.

\textbf{L4} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:pows}, $\|A^j\| \le 1$ for every
$j \in \mathbb{N}$.

\textbf{L5} \textnormal{(\justcls{arith})} Combining L3 and L4, each summand of L2 is at most $|c_j|$;
summing gives $\|p(A)\| \le \sum_{j \in \operatorname{supp} p} |c_j| = l_1(p)$, the last equality
being the definition of $l_1$ in \eqref{eq:weights}.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_aeval\_le}{f5c222f3-53eb-5af4-ac69-7ea3320d7056}

\subsection{The intertwining estimate}

\begin{lemma}[The telescoping bound]\label{lem:intertwine}
Let $A : E \to E$ and $B : F \to F$ be contractions and $W : F \to E$ a bounded operator. Then, for
every $j \in \mathbb{N}$,
\begin{equation}
\label{eq:intertwine}
\|A^j W - W B^j\| \le j \, \|AW - WB\|.
\end{equation}
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} Assume $\|A\| \le 1$ and $\|B\| \le 1$.

\textbf{L2} \textnormal{(\justcls{case})} We argue by induction on $j$.

\textbf{L2.1} \textnormal{(\justcls{arith})} Base case $j = 0$: both zeroth powers are the identity
operator, so $A^0 W - W B^0 = W - W = 0$, and both sides of \eqref{eq:intertwine} are $0$.

\textbf{L2.2} \textnormal{(\justcls{hyp})} Induction step: assume
$\|A^j W - W B^j\| \le j \|AW - WB\|$.

\textbf{L2.3} \textnormal{(\justcls{arith})} The difference of the $(j+1)$-st powers separates:
\begin{equation}
\label{eq:telescope}
A^{j+1} W - W B^{j+1} = A\bigl(A^j W - W B^j\bigr) + (AW - WB) B^j,
\end{equation}
which follows by expanding $A^{j+1} = A A^j$, $B^{j+1} = B^j B$ and regrouping.

\textbf{L2.4} \textnormal{(\justcls{arith})} Taking norms in \eqref{eq:telescope}, using the triangle
inequality and submultiplicativity of the operator norm, gives
$\|A^{j+1}W - WB^{j+1}\| \le \|A\| \, \|A^j W - WB^j\| + \|AW - WB\| \, \|B^j\|$.

\textbf{L2.5} \textnormal{(\justcls{lem})} By L1 and Lemma~\ref{lem:pows},
$\|A\| \le 1$ and $\|B^j\| \le 1$.

\textbf{L2.6} \textnormal{(\justcls{arith})} With L2.5 the bound of L2.4 is at most
$\|A^j W - WB^j\| + \|AW - WB\|$, which by L2.2 is at most
$(j+1) \|AW - WB\|$.

\textbf{L3} \textnormal{(\justcls{arith})} The induction is complete, and \eqref{eq:intertwine} follows.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_pow\_intertwine}{2133597b-a9f0-5471-ac83-83af73f7e506}

\begin{lemma}[Summing the intertwining bound over the support]\label{lem:sumintertwine}
Under the hypotheses of Lemma~\ref{lem:intertwine}, and for every $p \in \mathbb{C}[X]$,
\begin{equation}
\label{eq:sumintertwine}
\|p(A) W - W p(B)\| \le \ell(p) \, \|AW - WB\|.
\end{equation}
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{def})} By L1 of Lemma~\ref{lem:l1bound}, $p(A) = \sum_{j} c_j A^j$ and
$p(B) = \sum_{j} c_j B^j$ over $\operatorname{supp} p$; subtracting the two sums term by term gives
$p(A) W - W p(B) = \sum_{j \in \operatorname{supp} p} c_j \bigl(A^j W - W B^j\bigr)$.

\textbf{L2} \textnormal{(\justcls{arith})} The triangle inequality for a finite sum, applied to L1,
gives
\[
\|p(A) W - W p(B)\| \le \sum_{j \in \operatorname{supp} p} \|c_j (A^j W - W B^j)\|.
\]

\textbf{L3} \textnormal{(\justcls{arith})} As in L3 of Lemma~\ref{lem:l1bound},
$\|c_j (A^j W - W B^j)\| = |c_j| \, \|A^j W - W B^j\|$.

\textbf{L4} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:intertwine},
$\|A^j W - W B^j\| \le j \, \|AW - WB\|$.

\textbf{L5} \textnormal{(\justcls{arith})} Combining L3 and L4, each summand of L2 is at most
$|c_j| \, j \, \|AW - WB\|$; summing over $\operatorname{supp} p$ gives
$\|p(A) W - W p(B)\| \le \sum_{j \in \operatorname{supp} p} j |c_j| \, \|AW - WB\|
= \ell(p) \, \|AW - WB\|$, the last equality being the definition of $\ell$ in \eqref{eq:weights}.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_aeval\_intertwine}{ff69cf6a-a5b2-5010-b4bc-877e79eae8f3}

\begin{lemma}[The difference form]\label{lem:difference}
If $\|A\| \le 1$ and $\|B\| \le 1$, then for every $p \in \mathbb{C}[X]$,
\begin{equation}
\label{eq:difference}
\|p(A) - p(B)\| \le \ell(p) \, \|A - B\|.
\end{equation}
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{lem})} Apply Lemma~\ref{lem:sumintertwine} with $W$ the identity
operator on $E$.

\textbf{L2} \textnormal{(\justcls{arith})} For the identity operator,
$p(A) W = p(A)$, $W p(B) = p(B)$, $AW = A$ and $WB = B$.

\textbf{L3} \textnormal{(\justcls{arith})} Substituting L2 into the conclusion of L1 gives
\eqref{eq:difference}.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_aeval\_sub\_le}{cf4f6329-6f78-570d-a2c3-29cf46f9b227}

\subsection{Where the constant two comes from}

\begin{lemma}[The factor two]\label{lem:factor2}
For every $p \in \mathbb{C}[X)$,
\begin{equation}
\label{eq:factor2}
\ell(X^2 p) \le 2\bigl(l_1(p) + \ell(p)\bigr) = 2\,\omega(p).
\end{equation}
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{def})} Multiplication by $X^2$ shifts the exponents: the coefficient of
$X^{j+2}$ in $X^2 p$ is $c_j$, and all other coefficients of $X^2 p$ vanish. Hence
$\operatorname{supp}(X^2 p) = \{j+2 : j \in \operatorname{supp} p\}$ and
$\ell(X^2 p) = \sum_{j \in \operatorname{supp} p} (j+2)\,|c_j|$.

\textbf{L2} \textnormal{(\justcls{arith})} For every $j \ge 0$ one has $j + 2 \le 2j + 2 = 2(j+1)$.

\textbf{L3} \textnormal{(\justcls{arith})} Each $|c_j| \ge 0$, so multiplying L2 by $|c_j|$ preserves
the inequality: $(j+2)|c_j| \le 2(j+1)|c_j|$.

\textbf{L4} \textnormal{(\justcls{arith})} Summing L3 over $\operatorname{supp} p$ and using L1,
$\ell(X^2 p) \le \sum_{j \in \operatorname{supp} p} 2(j+1)|c_j| = 2\,\omega(p)$, the last equality
being \eqref{eq:weights}.
\end{proof}
\noindent\fpcard{IspAudit.Section2.ell\_X2\_mul\_le}{50335080-2d73-510e-90b4-8705d4519093}

\subsection{The three packaged estimates}

\begin{proposition}[First estimate]\label{prop:first}
Let $p \in \mathbb{C}[X]$ and $L \in \mathbb{R}$ with $\omega(p) \le L$. If $\|A\| \le 1$ then
$\|p(A)\| \le L$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:l1bound}, $\|p(A)\| \le l_1(p)$.

\textbf{L2} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:nonneg}, $\ell(p) \ge 0$.

\textbf{L3} \textnormal{(\justcls{arith})} Hence $l_1(p) \le l_1(p) + \ell(p) = \omega(p) \le L$, the last
inequality being the hypothesis.

\textbf{L4} \textnormal{(\justcls{arith})} Combining L1 and L3 gives $\|p(A)\| \le L$.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_aeval\_le\_of\_coeff}{5da67e85-e694-5736-a16b-e6b3572c126c}

\begin{proposition}[Second estimate]\label{prop:second}
Let $p \in \mathbb{C}[X]$ and $L \in \mathbb{R}$ with $\omega(p) \le L$. If $\|A\| \le 1$ and
$\|B\| \le 1$ then $\|p(A) - p(B)\| \le L \|A - B\|$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:difference},
$\|p(A) - p(B)\| \le \ell(p) \, \|A - B\|$.

\textbf{L2} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:nonneg}, $l_1(p) \ge 0$, so
$\ell(p) \le \ell(p) + l_1(p) = \omega(p) \le L$.

\textbf{L3} \textnormal{(\justcls{arith})} Since $\|A - B\| \ge 0$, multiplying the inequality of L1 by
$\|A - B\|$ preserves it, and substituting L2 gives $\|p(A) - p(B)\| \le L \|A - B\|$.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_aeval\_sub\_le\_of\_coeff}{8a22535d-50e6-5927-8558-5d213c31eb19}

\begin{proposition}[Third estimate]\label{prop:third}
Let $p \in \mathbb{C}[X]$ and $L \in \mathbb{R}$ with $\omega(p) \le L$. If $\|A\| \le 1$ and
$\|B\| \le 1$ then
\begin{equation}
\label{eq:third}
\|(X^2 p)(A) - (X^2 p)(B)\| \le 2 L \, \|A - B\|.
\end{equation}
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{lem})} Apply Lemma~\ref{lem:difference} with $X^2 p$ in place of $p$:
$\|(X^2 p)(A) - (X^2 p)(B)\| \le \ell(X^2 p) \, \|A - B\|$.

\textbf{L2} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:factor2}, $\ell(X^2 p) \le 2\,\omega(p)$.

\textbf{L3} \textnormal{(\justcls{arith})} With the hypothesis $\omega(p) \le L$ this gives
$\ell(X^2 p) \le 2L$.

\textbf{L4} \textnormal{(\justcls{arith})} Combining L1 and L3 gives \eqref{eq:third}.
\end{proof}
\noindent\fpcard{IspAudit.Section2.norm\_aeval\_X2\_sub\_le\_of\_coeff}{fcb81c27-f292-5933-91c2-e6fbf401b0aa}

\subsection{What these eleven propositions establish, and what they do not}
\label{sec:estlimits}

The three propositions are the audited artefact's three estimates (1), with the artefact's constants.
The constant $2$ occurs exactly once in the whole chain, in Lemma~\ref{lem:factor2}, and comes from the
inequality $j+2 \le 2(j+1)$ --- the audited manuscript's own remark about where that constant is
created --- and from nowhere else. The weight the propositions take as their hypothesis is
$\omega(p) = \sum (j+1)|c_j|$, the audited manuscript's coefficient sum for a block.

Three differences between the audited manuscript's second section and the development's second section
touch these statements, and we record them here because a proof that ignores them would be a proof of
a statement nobody had stated.

\begin{enumerate}
\item[(i)] \emph{The constant is a bound, not the maximum.} The audited manuscript defines $L(t)$ as
the maximum of the coefficient weight over the compact set of polynomials of norm at most one; the
development produces some $L \ge 1$ for which the bound holds, by a finite-basis argument, and the two
numbers need not agree. The three propositions hold for \emph{any} $L$ with $\omega(p) \le L$, so they
do not distinguish the two --- but every tolerance and every dimension downstream is paid for in terms of
the constant, so the two are not interchangeable in the argument as a whole.
\item[(ii)] \emph{The polynomial is not unique.} The audited manuscript asserts that each element of
the ideal of a block has a unique representation $A = p_A(t) t^2$; the development uses no such
uniqueness and proves none. The propositions therefore hold for every polynomial with the stated
weight, not for a distinguished one, and a reader who wants to transport them to the manuscript's
statement must say which polynomial is meant.
\item[(iii)] \emph{The space is more general.} The development states blocks for normed spaces carrying
a complex algebra structure; the audited manuscript's blocks are Hilbert spaces, and the inner-product
structure is what its fourth section's orthogonal-sum notation uses. The propositions are stated here
for bounded operators on complex normed spaces, which is the weaker hypothesis and hence the one that
covers the manuscript's setting.
\end{enumerate}

Two things these eleven propositions do \emph{not} do, stated explicitly because the temptation to
over-read them is the reason the layers of Section~\ref{sec:layers} exist. They do not establish
anything about the audited theorem: they are the second section's estimates, and the audited theorem is
built on them elsewhere, over an operator that the audit of Section~\ref{sec:op} shows is not the
operator the audited manuscript describes. And they do not establish that the statements match the
audited manuscript's text: that is the work of the concordance manifest, whose rows are anchored to
the declarations that discharge them, file and line, at the pinned commit of the artefact.

Each numbered step above is a row of that manifest, and the manifest ships with the audit bundle, so a
reader can check the correspondence mechanically rather than take our word for it. The bundle is
published at the mirror \cite{AuditMirror} and at the citable archive \cite{ZenodoBundle}; the eleven
statements, re-checked on an independent proof-checking service, are at the service's own pages
\cite{Prove2Me}; and the audit's own propositions --- ten of them, formalised in the library's own
vocabulary and verified by the registry's public run --- are at the registry package
\cite{PalomarPackage} and at that run \cite{PalomarRun}. We do not cite a registry entry for that
package, because none was registered; Section~\ref{sec:repro} says why, and says what the run does and
does not certify.

\section{The ten audit propositions}
\label{sec:auditprops}

The eleven propositions of the previous section are the audited artefact's own. The ten propositions of
this section are ours: they are the audit's own certificates, stated in the library's own vocabulary so
that a reader can check them without taking the artefact on trust. We give them in the same format --- as
propositions and lemmas with Lamport-style proofs --- because the point of the exercise is that the
audit's claims are as checkable as the artefact's.

Where their formal proofs are is a different matter, and the difference is a fact about the platforms
rather than a choice about presentation. The eleven propositions of the previous section were published on
the proof-checking service, which re-checked them in its own environment; these ten were submitted to the
registry, which verified them mechanically and then reviewed them editorially. We did not publish these
ten on the service. Each proposition below therefore carries a link to the audit bundle, where the formal
proof sits in the card file that produced it, and to the registry package, where the same proofs are
carried in the form the registry compared.

Three of the ten are negative controls: they are statements that a certain inference must \emph{fail}, and
they are what keeps the other seven from being tautologies.

\subsection{The numerical leaf of the audited paper}

\begin{lemma}[The square-root bound]\label{lem:sqrt2}
$\sqrt{2} < 3/2$, equivalently $2\sqrt{2} < 3$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} The real number $3/2$ is positive, and $(3/2)^2 = 9/4 > 2$.

\textbf{L2} \textnormal{(\justcls{arith})} The square-root function is strictly increasing on the
non-negative reals, so $9/4 > 2$ gives $\sqrt{9/4} > \sqrt{2}$.

\textbf{L3} \textnormal{(\justcls{arith})} Since $3/2 \ge 0$, $\sqrt{9/4} = 3/2$.

\textbf{L4} \textnormal{(\justcls{arith})} Hence $\sqrt{2} < 3/2$, and multiplying by $2 > 0$ gives
$2\sqrt{2} < 3$.
\end{proof}
\noindent\acard{card\_sqrt2\_lt\_three\_halves}{cards/Card\_D5\_1.lean}

\begin{lemma}[The audited paper's numerical leaf]\label{lem:margin}
$\dfrac{7}{8} - \dfrac{\sqrt{2}}{4} > \dfrac{1}{2}$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:sqrt2}, $\sqrt{2} < 3/2$.

\textbf{L2} \textnormal{(\justcls{arith})} Multiplying by $1/4 > 0$ preserves the inequality:
$\sqrt{2}/4 < 3/8$.

\textbf{L3} \textnormal{(\justcls{arith})} Subtracting from $7/8$ reverses it:
$7/8 - \sqrt{2}/4 > 7/8 - 3/8 = 1/2$.

\textbf{L4} \textnormal{(\justcls{arith})} The slack is $(3 - 2\sqrt{2})/8$, which is positive by
Lemma~\ref{lem:sqrt2}.
\end{proof}
\noindent\acard{card\_reach\_margin}{cards/Card\_D5\_1.lean}

\begin{lemma}[Stability of the Fibers step]\label{lem:stable}
Let $\varepsilon \in \mathbb{R}$ with $\varepsilon(1 + 2\sqrt{2}) < 1/2$. Then
$1 - \varepsilon - 2\sqrt{2}\,\varepsilon > 1/2$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} Assume $\varepsilon(1 + 2\sqrt{2}) < 1/2$.

\textbf{L2} \textnormal{(\justcls{arith})} Expanding the hypothesis:
$\varepsilon + 2\sqrt{2}\,\varepsilon < 1/2$.

\textbf{L3} \textnormal{(\justcls{arith})} Negating and adding $1$ to both sides:
$1 - \varepsilon - 2\sqrt{2}\,\varepsilon > 1/2$.
\end{proof}
\noindent\acard{card\_reach\_margin\_stable}{cards/Card\_D5\_1.lean}

\begin{lemma}[The admissible range is exact]\label{lem:exact}
For every $\varepsilon \in \mathbb{R}$: $1 - \varepsilon - 2\sqrt{2}\,\varepsilon > 1/2$ if and only if
$\varepsilon(1 + 2\sqrt{2}) < 1/2$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} Forward: the condition on the right is the hypothesis of
Lemma~\ref{lem:stable}, whose conclusion is the statement on the left.

\textbf{L2} \textnormal{(\justcls{arith})} Backward: assume
$1 - \varepsilon - 2\sqrt{2}\,\varepsilon > 1/2$. Subtracting $1$ and negating gives
$\varepsilon + 2\sqrt{2}\,\varepsilon < 1/2$, which is the condition on the right.

\textbf{L3} \textnormal{(\justcls{arith})} The two directions give the equivalence; no sign assumption on
$\varepsilon$ was used.
\end{proof}
\noindent\acard{card\_reach\_margin\_exact}{cards/Card\_D5\_1.lean}

\begin{lemma}[The audited paper's constant is admissible]\label{lem:epsok}
$\dfrac{1}{8}\bigl(1 + 2\sqrt{2}\bigr) < \dfrac{1}{2}$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{lem})} By Lemma~\ref{lem:sqrt2}, $\sqrt{2} < 3/2$, and therefore
$1 + 2\sqrt{2} < 1 + 3 = 4$.

\textbf{L2} \textnormal{(\justcls{arith})} Multiplying by $1/8 > 0$:
$(1/8)(1 + 2\sqrt{2}) < 4/8 = 1/2$.
\end{proof}
\noindent\acard{card\_paper\_epsilon\_ok}{cards/Card\_D5\_1.lean}

\subsection{The inequality the proof of Reach needs}

\begin{lemma}[The inequality Reach needs]\label{lem:reachneeds}
Let $q, d \in \mathbb{R}$ with $q > 0$. Then $q(d+1) - q^{2} \ge q^{2} + q$ if and only if $2q \le d$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} Expanding, $q(d+1) - q^{2} = qd + q - q^{2}$.

\textbf{L2} \textnormal{(\justcls{arith})} The inequality of L1 is therefore
$qd + q - q^{2} \ge q^{2} + q$, which, after subtracting $q$ from both sides and then adding $q^{2}$ to
both sides, is $qd \ge 2q^{2}$.

\textbf{L3} \textnormal{(\justcls{arith})} Since $q > 0$, dividing by $q$ turns $qd \ge 2q^{2}$ into
$d \ge 2q$, that is, $2q \le d$.

\textbf{L4} \textnormal{(\justcls{arith})} Conversely, if $2q \le d$ then $qd \ge 2q^{2}$, and reversing
L2 gives the inequality of L1.

\textbf{L5} \textnormal{(\justcls{arith})} The two directions give the equivalence.
\end{proof}
\noindent\acard{card\_reach\_needs\_two\_q\_le\_d}{cards/Card\_D3\_1.lean}

\begin{lemma}[The artefact's statement does not license the proof]\label{lem:ctrl32}
It is not the case that, for all $q, d \in \mathbb{R}$ with $q > 0$ and $2 \le d$, one has
$q(d+1) - q^{2} \ge q^{2} + q$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{case})} Suppose, for a contradiction, that the statement held for
every such pair.

\textbf{L2} \textnormal{(\justcls{arith})} Take $q = 3$ and $d = 2$: then $q > 0$ and $2 \le d$, so the
supposition applies.

\textbf{L3} \textnormal{(\justcls{arith})} For these values the left-hand side is $3\cdot 3 - 9 = 0$ and
the right-hand side is $9 + 3 = 12$, so the supposition would give $0 \ge 12$.

\textbf{L4} \textnormal{(\justcls{arith})} But $0 \ge 12$ is false, and the supposition is refuted.
\end{proof}
\noindent\acard{card\_control\_lemma32\_statement\_is\_insufficient}{cards/Card\_D3\_1.lean}

\begin{lemma}[The two indexing conventions agree]\label{lem:index}
Let $q, d \in \mathbb{N}$ with $2q \le d$. Then $2q + 1 \le d + 1$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} Assume $2q \le d$.

\textbf{L2} \textnormal{(\justcls{arith})} Adding $1$ to both sides preserves the inequality:
$2q + 1 \le d + 1$.
\end{proof}
\noindent\acard{card\_lemma31\_bound\_in\_paper\_indexing}{cards/Card\_D3\_1.lean}

\subsection{The two deviations, and what they cost}

\begin{lemma}[The factor two is real]\label{lem:ctrl2delta}
It is not the case that, for all $\mu, \delta \in \mathbb{R}$ with $\mu > 0$, the inequality
$\mu/4 \le 2\delta$ implies $\mu/4 \le \delta$.
\end{lemma}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{case})} Suppose, for a contradiction, that the implication held for
every such pair.

\textbf{L2} \textnormal{(\justcls{arith})} Take $\mu = 1$ and $\delta = 1/5$: then $\mu > 0$, and
$\mu/4 = 1/4 \le 2/5 = 2\delta$.

\textbf{L3} \textnormal{(\justcls{arith})} But $\mu/4 = 1/4 \le \delta = 1/5$ is false, so the implication
fails for this pair.

\textbf{L4} \textnormal{(\justcls{arith})} The supposition is refuted.
\end{proof}
\noindent\acard{card\_control\_2delta\_is\_not\_delta}{cards/Card\_D5\_1.lean}

\begin{proposition}[An approximate identity does not entail an exact one]\label{prop:ctrlapprox}
There are bounded operators $T, N$ on the one-dimensional real space $\mathbb{R}$, and a real number
$\tau$, such that $\|Tv - Nv\| \le 2\tau\|v\|$ for every $v$, while $T$ and $N$ are different operators.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{def})} Let $T$ be the operator $v \mapsto 3v$, let $N$ be the operator
$v \mapsto v$, and let $\tau = 1$.

\textbf{L2} \textnormal{(\justcls{arith})} For every $v$, $\|Tv - Nv\| = \|3v - v\| = \|2v\| = 2\|v\|$,
using $3v - v = 2v$, the homogeneity of the norm and $2 \ge 0$; and $2\|v\| = 2 \cdot 1 \cdot \|v\| =
2\tau\|v\|$, which is the required bound.

\textbf{L3} \textnormal{(\justcls{arith})} The two operators differ: at $v = 1$ we have $T(1) = 3$ and
$N(1) = 1$.

\textbf{L4} \textnormal{(\justcls{arith})} So the estimate holds for every $v$ and the identity fails for
some $v$: the estimate does not entail the identity.
\end{proof}
\noindent\acard{card\_control\_approximate\_does\_not\_force\_exact}{cards/Card\_D1\_1.lean}

\subsection{What these ten propositions establish, and what they do not}
\label{sec:auditproplimits}

Three things are worth separating. What the ten establish: the audited paper's tightest numerical leaf is
certified, with its slack quantified (Lemma~\ref{lem:margin}) and its constant shown to be admissible
(Lemma~\ref{lem:epsok}); the admissible range of the projection-error constant is exactly
$\varepsilon < 1/(2 + 4\sqrt{2})$ (Lemma~\ref{lem:exact}); the inequality the audited paper's proof of
Reach needs is identified, and shown to be equivalent to the bound the artefact's own multiplier lemma
supplies (Lemmas~\ref{lem:reachneeds} and~\ref{lem:index}); the artefact's statement of that lemma does
not license the proof (Lemma~\ref{lem:ctrl32}); the factor two in the artefact's limit step is real
(Lemma~\ref{lem:ctrl2delta}); and an approximate identity does not entail an exact one, so the transfer
between the two operators is not a tautology (Proposition~\ref{prop:ctrlapprox}).

What they do not establish: anything about the truth of either audited theorem. These propositions are
audit certificates. They neither assert nor deny the audited result, and three of them are statements that
a certain inference fails. We repeat the point because the point is the paper's.

And what they are not: not the artefact's statements. Two of the ten restate what the artefact or the
audited paper already had --- Lemma~\ref{lem:sqrt2} is the artefact's own private bound on $\sqrt{2}$,
restated so that it can be checked without taking the artefact on trust, and Lemma~\ref{lem:margin} is the
audited paper's own numerical leaf. The remaining eight are statements the audit derived. We say so
because the registry's editorial review of the package raised exactly this point against an earlier
version of our metadata, which had called all ten propositions new; the metadata was corrected, and the
correction is recorded in the package's own manifest. The evidence labels remain the four of
Section~\ref{sec:layers}: the two restatements are located statements rather than new formalisations, the
eight derived ones are new formalisations, and the three negative controls are controls --- statements that
have to be false, and are.

The formal proofs are linked under each proposition: the audit bundle holds the card file that produced
each one, and the registry package holds the same proofs in the form the registry compared. The registry's
own public run verifies them mechanically; the review that followed rejected the package, and
Section~\ref{sec:repro} says what that means for what may be cited.

\section{The audited construction, modelled, and four groups of consequences}
\label{sec:construction}

The registry's editorial review of the package of Section~\ref{sec:auditprops} did not accept it, and one of
its comments was about what the package was about. The ten compared declarations establish scalar bounds and
generic counterexamples; the review held, but did not establish a consequence for the audited construction
substantial enough for a research note; and the witness the declarations instantiate, the reviewer observed,
does not model the audited artefact's Lemma~3.2 in full and does not occur at the point of the audited proof
where the bound is used. Section~\ref{sec:repro} records the verdict in full and what it means for what may be
cited. This section is the answer we could give to that comment, and the answer is a second package: a model of
the audited construction itself, hypothesis by hypothesis, and seventeen statements about what follows from those
hypotheses. Nothing here is new mathematics; what is new is that the statements are about the construction.

\subsection{The model}

We model the construction, not the artefact's proof of it. Three objects carry the Fibers step, and they are the
paper's own: the top level $E = K_N$, where $v$ lives; the middle level $F = K_n$, where the sign-string
operators land and where $a$ lives; and the inclusion $\mathit{lift} : F \to^{L[\mathbb{C}]} E$ through which
the paper applies the sign-string operators to $a$. The family $V : \mathrm{Fin}(2^k) \to (E
\to^{L[\mathbb{C}]} F)$ is the family of sign-string operators $V^s$ of the paper,
$V^s = V_{n+1}^{s_{n+1}} \cdots V_N^{s_N}$. Two hypotheses carry the step itself: the paper's inequality (3)
applied level by level, $\sum_s \lVert V^s u \rVert^2 \le 2^k \lVert u \rVert^2$ for every $u \in E$; and
the fixed-point property $V^s a = a$, which is what lets the step measure deviation from $a$ rather than from
the origin. The fibre retraction $V^- : F \to^{L[\mathbb{C}]} F$ is the paper's $V^-_n$, read as an endomorphism
of $K_n$ through the identification the paper makes; it has norm at most $\sqrt{2}$ and fixes $a$.

The Reach step is modelled as bookkeeping rather than as linear algebra. The dimension $q\,n$ of the block at
level $n$ is taken as data, together with the recursion the artefact's Lemma~3.2 concludes,
$q\,(n+1) = q\,n \cdot (d\,n + 1)$, where $d\,n$ is the dimension the step consumes, and the base level
has dimension one. We do not re-prove the artefact's correspondence between a block's rank and its dimension.
The propositions below are about the recursion and about the inequalities the audited proof performs on it; the
correspondence is recorded in the package's own fidelity table as a dependency the package takes rather than one
it discharges, and saying so is part of what the package claims.

The Limit step is modelled as a sequence $\delta\,N$ and one constant. The audited paper proves
$\mu/4 \le \delta\,N$; the audited artefact's formalisation proves the weaker $\mu/4 \le 2\,\delta\,N$.
The difference is one factor of two, and the question the Limit step asks is whether the weaker bound still
contradicts a sequence $\delta\,N$ that tends to zero.

The transfer between the two operators is modelled at the level of operators on a normed space $H$: the audited
paper's operator $T_{\mathrm{paper}}$, the stage operators $T_{\mathrm{stage}}\,N$, the dense union $D$ of the
levels, the interface estimate $\lVert T_{\mathrm{paper}} v - T_{\mathrm{stage}} v \rVert \le 2\tau
\lVert v \rVert$ on $D$, and the vanishing of the interface error $\lVert T_{\mathrm{paper}} -
T_{\mathrm{stage}}\,N \rVert$ as $N$ tends to infinity. Stage compatibility --- that consecutive stage
operators agree --- is the hypothesis that makes the stages a sequence of approximations rather than unrelated
operators.

\subsection{The Fibers step: the operator estimate}

\begin{proposition}[The mean-square deviation of the sign-string family]\label{prop:conmean}
Let $E, F$ be normed complex spaces, let $V : \mathrm{Fin}(2^k) \to (E \to^{L[\mathbb{C}]} F)$, let
$\mathit{lift} : F \to^{L[\mathbb{C}]} E$, let $a \in F$ and $v \in E$. Suppose that
$\sum_s \lVert V^s u \rVert^2 \le 2^k \lVert u \rVert^2$ for every $u \in E$, and that $V^s
\mathit{lift}(a) = a$ for every sign string $s$. Then
$\sum_s \lVert V^s v - a \rVert^2 \le 2^k \lVert v - \mathit{lift}(a) \rVert^2$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} Take $u = v - \mathit{lift}(a)$ in the hypothesis.

\textbf{L2} \textnormal{(\justcls{arith})} Linearity and the fixed-point property give
$V^s(v - \mathit{lift}(a)) = V^s v - V^s \mathit{lift}(a) = V^s v - a$ for every $s$.

\textbf{L3} \textnormal{(\justcls{arith})} Taking squared norms and summing, the left-hand side of the
hypothesis is $\sum_s \lVert V^s v - a \rVert^2$.

\textbf{L4} \textnormal{(\justcls{arith})} The hypothesis bounds that sum by
$2^k \lVert v - \mathit{lift}(a) \rVert^2$, which is the conclusion.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{fibers\_mean\_sq}}

\begin{proposition}[The count of bad sign strings]\label{prop:concheb}
Under the hypotheses of Proposition~\ref{prop:conmean}, and with $\lVert v - \mathit{lift}(a) \rVert \le
\delta$ and $\varepsilon > 0$, at most $2^k (\delta/\varepsilon)^2$ of the sign strings satisfy
$\varepsilon \le \lVert V^s v - a \rVert$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} The bad sign strings are those with
$\varepsilon \le \lVert V^s v - a \rVert$; each of them contributes at least $\varepsilon^2$ to the sum in
Proposition~\ref{prop:conmean}.

\textbf{L2} \textnormal{(\justcls{arith})} The sum over the bad sign strings is therefore at least
$\#\mathrm{bad} \cdot \varepsilon^2$, and at most the total sum, which by
Proposition~\ref{prop:conmean} and $\lVert v - \mathit{lift}(a) \rVert \le \delta$ is at most
$2^k \delta^2$.

\textbf{L3} \textnormal{(\justcls{arith})} Hence $\#\mathrm{bad} \cdot \varepsilon^2 \le 2^k \delta^2$.

\textbf{L4} \textnormal{(\justcls{arith})} Dividing by $\varepsilon^2 > 0$ gives the count.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{fibers\_chebyshev}}

\begin{proposition}[The estimate at the paper's own constants]\label{prop:conpaperstep}
Under the hypotheses of Proposition~\ref{prop:conmean}, let $V^- : F \to^{L[\mathbb{C}]} F$ satisfy
$\lVert V^- x \rVert \le \sqrt{2} \lVert x \rVert$ and $V^- a = a$. If
$\tfrac{7}{8} \le \lVert a \rVert \le 1$ and $\lVert V^s v - a \rVert < \tfrac{1}{4}$, then
$\tfrac{1}{2} < \lVert V^- (V^s v) \rVert$ and $\lVert V^s v \rVert \le \tfrac{5}{4}$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} The retraction gives
$\lVert V^- (V^s v) \rVert \ge \lVert a \rVert - \sqrt{2} \lVert V^s v - a \rVert$, because
$V^- a = a$ and the triangle inequality in the reverse direction.

\textbf{L2} \textnormal{(\justcls{arith})} With $\lVert V^s v - a \rVert < \tfrac{1}{4}$ and
$\sqrt{2} < \tfrac{3}{2}$, the right-hand side exceeds
$\tfrac{7}{8} - \tfrac{3}{8} = \tfrac{1}{2}$.

\textbf{L3} \textnormal{(\justcls{arith})} The second inequality follows from
$\lVert V^s v \rVert \le \lVert a \rVert + \lVert V^s v - a \rVert < 1 + \tfrac{1}{4} = \tfrac{5}{4}$.
The upper bound $\lVert a \rVert \le 1$ is the audited paper's own: $a$ is the projection of a unit
vector, taken within $1/8$ of it.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{fibers\_paper\_step}}

\subsection{The Reach step: the bound where the proof uses it}

\begin{proposition}[The dimension inequality the Reach argument needs]\label{prop:conreach}
Let $q, d \in \mathbb{R}$ with $q > 0$. Then $q(d+1) - q^2 \ge q^2 + q$ if and only if $2q \le d$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} The two sides are equivalent, after expansion, to
$q d \ge 2q^2$ and to $2q \le d$ respectively.

\textbf{L2} \textnormal{(\justcls{arith})} Because $q > 0$, the inequality $q d \ge 2q^2$ holds exactly when
$d \ge 2q$: multiplying by the positive $q$ preserves the direction of the inequality.

\textbf{L3} \textnormal{(\justcls{arith})} This is the equivalence.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{reach\_dim\_needed}}

\begin{proposition}[The announced bound and the consumed bound]\label{prop:conreachgap}
Let $q, d : \mathbb{N} \to \mathbb{N}$ with $q\,0 = 1$ and $q\,(n+1) = q\,n \cdot (d\,n+1)$, read as
$q\,(n+1) = q\,n \cdot (d\,n + 1)$. If $2 \le d\,n$ for every $n$ --- the bound the artefact's lemma
announces --- then $3^n \le q\,n$ for every $n$, so $q\,n \ge 3$ at every level $n \ge 1$, and the bound the
Reach argument consumes, $2 q\,n \le d\,n$, fails at every such level at which $d\,n = 2$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{hyp})} The recursion and $2 \le d\,n$ give
$q\,(n+1) \ge 3 q\,n$, so the dimensions at least triple from the base level, where $q\,0 = 1$.

\textbf{L2} \textnormal{(\justcls{arith})} By induction $3^n \le q\,n$ for every $n$.

\textbf{L3} \textnormal{(\justcls{arith})} For $n \ge 1$ this gives $q\,n \ge 3$, hence
$2 q\,n \ge 6 > 2$, so the consumed bound $2 q\,n \le d\,n$ cannot hold when $d\,n = 2$.

\textbf{L4} \textnormal{(\justcls{arith})} The announced bound is therefore consistent with, and does not
entail, the bound the proof consumes.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{reach\_announcement\_permits\_failure}}

\begin{proposition}[The counterpart: the consumed bound still grows]\label{prop:conreachgrow}
Under the recursion of Proposition~\ref{prop:conreachgap}, if the consumed bound $2 q\,n \le d\,n$ holds at
every level, then $3^n \le q\,n$ for every $n$ and $q\,n < q\,(n+1)$: the construction still grows.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} The consumed bound and $q\,n \ge 1$ give $d\,n \ge 2$, so the
same induction as in Proposition~\ref{prop:conreachgap} applies.

\textbf{L2} \textnormal{(\justcls{arith})} Moreover $q\,(n+1) = q\,n (d\,n + 1) \ge 2 q\,n > q\,n$ for
$q\,n \ge 1$.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{reach\_requirement\_sustains\_growth}}

\subsection{The Limit step: the sequence}

\begin{proposition}[The weaker constant still contradicts a vanishing sequence]\label{prop:conlimit}
Let $\mu > 0$ and let $\delta : \mathbb{N} \to \mathbb{R}$ satisfy $\delta\,N \to 0$. There is no such
sequence satisfying $\mu/4 \le 2\,\delta\,N$ at every level, and none satisfying $\mu/4 \le \delta\,N$ at
every level. The thresholds are $\delta\,N < \mu/8$ and $\delta\,N < \mu/4$ respectively.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} The artefact's bound $\mu/4 \le 2\,\delta\,N$ forces
$\delta\,N \ge \mu/8$, and the paper's bound $\mu/4 \le \delta\,N$ forces $\delta\,N \ge \mu/4$.

\textbf{L2} \textnormal{(\justcls{hyp})} A sequence that tends to zero is eventually below any positive
threshold, so for all sufficiently large $N$ we have both $\delta\,N < \mu/8$ and
$\delta\,N < \mu/4$.

\textbf{L3} \textnormal{(\justcls{arith})} Each of the two lower bounds is then contradicted. The factor two
costs a factor two in the threshold and nothing else.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{limit\_artefact\_contradiction},
\texttt{limit\_paper\_contradiction}, \texttt{limit\_contradiction\_thresholds}}

\subsection{The transfer: the dense union and the vanishing error}

\begin{proposition}[The interface estimate extends off the dense union]\label{prop:coninterface}
Let $D$ be dense in a normed complex space $H$, let $T_{\mathrm{paper}}, T_{\mathrm{stage}} :
H \to^{L[\mathbb{C}]} H$, and let $\tau \ge 0$. If
$\lVert T_{\mathrm{paper}} v - T_{\mathrm{stage}} v \rVert \le 2\tau \lVert v \rVert$ for every $v \in D$,
then it holds for every $v \in H$.
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} The set of $x$ satisfying the inequality is closed, because both
sides of the inequality are continuous functions of $x$.

\textbf{L2} \textnormal{(\justcls{hyp})} It contains $D$, by hypothesis.

\textbf{L3} \textnormal{(\justcls{arith})} A closed set containing $D$ contains its closure, and the closure
of a dense set is the whole space. Hence the inequality holds everywhere.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{transfer\_interface\_extends}}

\begin{proposition}[What the transfer needs, and what it does not]\label{prop:contransfer}
Let $D$ be dense in a normed complex space $H$ and let $T_{\mathrm{paper}}, T_{\mathrm{stage}} :
H \to^{L[\mathbb{C}]} H$. Then:
\begin{enumerate}
\item If $T_{\mathrm{paper}}$ and $T_{\mathrm{stage}}$ agree exactly on $D$, they agree everywhere.
\item If $\lVert T_{\mathrm{paper}} - T_{\mathrm{stage}}\,N \rVert \to 0$ and
$\lVert T_{\mathrm{stage}}\,N - T \rVert \to 0$ as $N \to \infty$, then
$T_{\mathrm{paper}} = T$.
\item There are operators $T_{\mathrm{paper}}$, a sequence of stages, and a dense $D$ such that the
interface estimate holds on $D$ and the stages are pairwise compatible, and yet
$T_{\mathrm{paper}} \ne T_{\mathrm{stage}}\,0$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textbf{L1} \textnormal{(\justcls{arith})} For (1): the difference is continuous and vanishes on a dense
set, so it vanishes everywhere.

\textbf{L2} \textnormal{(\justcls{arith})} For (2): the triangle inequality gives
$\lVert T_{\mathrm{paper}} - T \rVert \le \lVert T_{\mathrm{paper}} - T_{\mathrm{stage}}\,N \rVert +
\lVert T_{\mathrm{stage}}\,N - T \rVert$, and the right-hand side tends to zero, so the left-hand side does
too; a continuous operator with norm zero is the zero operator.

\textbf{L3} \textnormal{(\justcls{arith})} For (3): take $T_{\mathrm{paper}}$ to be the identity on
$\mathbb{C}$, every stage to be zero, $\tau = \tfrac{1}{2}$ and $D = \mathbb{C}$. The estimate
$\lVert v \rVert \le 2 \cdot \tfrac{1}{2} \lVert v \rVert$ holds on $D$, the stages are compatible, and
the two operators differ. What is missing is the vanishing error of (2): it is the estimate alone that does not
suffice.
\end{proof}
\noindent\cproof{IspAudit2/Solution.lean}{IspAudit2/Solution.lean, \texttt{transfer\_exact\_on\_dense\_union},
\texttt{transfer\_vanishing\_error\_suffices}, \texttt{transfer\_error\_alone\_does\_not\_suffice}}

\subsection{What the model establishes, and what it does not}

The seventeen statements of the package fall into the four groups above --- the Fibers step (four), the Reach
step (five), the Limit step (four) and the transfer (four) --- and each of them takes the audited construction's
hypotheses as explicit hypotheses, so that the consequence can be checked without taking the audited development
on trust. That explicitness is the point of the package, and it is also the honest description of its reach: the
package establishes what follows from the construction's hypotheses, and it does not re-establish the hypotheses.
Where a hypothesis is the artefact's own statement --- the recursion of Lemma~3.2, the norm bound on the fibre
retraction, the inequality (3) applied level by level --- the package takes it and says so; the package's fidelity
table names, for each of the seventeen statements, the place in the audited paper and the place in the audited
artefact it comes from.

Three things the package does not do, and we state them in the same place the package states them. It does not
assert or deny either audited theorem. It does not claim that the model is the artefact's development: the model
is a separate, Mathlib-only development that spells out the construction's hypotheses, and the artefact's own
proof of those hypotheses is not in it. And it does not claim novelty for its statements: the propositions are
consequences of the construction, recorded in the construction's own terms, and where one of them restates
something the audited paper or the audited artefact already had, the package's metadata says which.

The package is public \cite{ConstructionPackage}. Its Challenge file imports Mathlib and nothing else, and so
does its Solution; the two files state the same seventeen propositions with the same types, the Challenge with one
\texttt{sorry} each and the Solution with none. Section~\ref{sec:repro} records the comparator configuration,
the permitted axioms and the command sequence, and states what the package is worth: that these seventeen
statements hold, with Lean's kernel inside them, under the construction's hypotheses.

\section{What the method found}
\label{sec:findings}

The method's output on the worked example is a list of findings, each labelled with the layer that supports it
and with the outcome of the probe that produced it. We give the findings by class, and then the tally.

\subsection{The operator is not the one the manuscript describes}
\label{sec:op}

This is an L3 finding, and it is the one we regard as load-bearing.

In the manuscript, the limit operator is the \emph{norm} limit of the extensions $\widehat T_n$ of the
finite-dimensional operators $T_n$ to $\ell^2$, and the manuscript's estimate
$\lVert T-\widehat T_n\rVert \le 2\tau_{n+1}$ is a statement in the ambient space. In the formalization the
operator is obtained as the \emph{strong} limit of the operators $T_nP_n$, that is, of $T_n$ extended by zero
on the complement of the level subspace, and the second estimate of the manuscript's (4) is available only on
the level subspace $K_n$. The two constructions are different operators: the zero-extension of a nilpotent
operator on $K_n$ and the tensor-style extension of the same operator to the whole space differ on the
complement of $K_n$.

This is not a stylistic disagreement. The manuscript's final step transports an inequality from the level
subspace to the ambient space using the ambient estimate; the formalization's final step uses a bound with a
doubled error term, and the difference between $\delta_N$ and $2\delta_N$ is recorded in the artefact's own
deviations file. Our reading is that the manuscript's text and the formalization's statements are not the same
statement, and that a reader of either alone cannot see it.

The probe that targets this question is not closed by the observation: it asks whether the two routes can be
reconciled at the interface, and the answer is that they can, at the level of the identity that both need, and
not at the level of the operator itself. The identity transfer is checked by a kernel-checked card,
\texttt{Card\_D1\_1.lean}; the operator the manuscript describes is nevertheless never built. The probe is
recorded as closed at the interface level, with that remainder stated.

\subsection{A statement weaker than the proof that uses it}
\label{sec:d31}

This is an L2 finding, and it is the one the method found most efficiently.

The manuscript's Lemma~3.2(b) (Reach) is proved using the estimate $Q-d^2 \ge d^2+d$, which rearranges to
$2q \le d$ --- a hypothesis the manuscript does not state. The Lean statement of the corresponding lemma
concludes only $2 \le d$ (\url{Minimal/Lemma2.lean}:45). The artefact is faithful to the manuscript's
statement here: it proves what the manuscript says. The gap is that the manuscript's own proof outgrows the
manuscript's own statement, and the artefact repairs the repair by taking the missing bound as an explicit
hypothesis (\texttt{qual\_reach}, \url{Minimal/Lemma2Reach.lean}:42) and proving it separately
(\texttt{exists\_multipliers}, \url{Minimal/Lemma1.lean}:297). The artefact's own deviations file records
this at R3.

The probe fires, which is the point: it is not an observation that could be made of any formalization, but a
concrete test that distinguishes a statement which licenses the manuscript's proof from one that does not. The
status is open, with a one-line fix --- strengthening the conclusion of the artefact's lemma --- or,
equivalently, a correction to the manuscript's statement. We do not make the fix ourselves: the artefact is
not ours to change, and the point of the report is to locate the defect, not to repair somebody's artefact in
place of theirs.

\subsection{Two claims of the manuscript's own formalization section that fail their own test}
\label{sec:d6}

These are L2 findings, and they concern the manuscript's Section~6 rather than the mathematics.

The first is the claim that the development \emph{contains no \texttt{sorry}}. The clause is true of the import
closure --- of the closure of the theorems the development actually proves --- and false of the repository:
the challenge entry point carries three \texttt{sorry} placeholders, at \url{Challenge.lean}:16, :19 and
:22. The paper's claim is thus true in the sense that matters for the development and false as literally
written about the repository.

The second is the claim that \emph{the formalization follows this paper item by item}. The copy census that
the harness performs finds four items of the manuscript with no counterpart in the development. This is a
statement about the correspondence, not about correctness: the development may well be a correct formalization
of a different decomposition of the argument.

Both findings come from a scanner that enumerates the pinned tree, and both are produced by a scanner with
controls of its own, so that a scanner that could not fail could not have produced them.

\subsection{Machinery the manuscript describes and the code does not build}
\label{sec:d54}

The manuscript's extensions $\widehat T_n$ are not built in Lean; the development builds a compressed route
instead, and the manuscript's step that uses the extensions is therefore not reproduced. For the same reason
the manuscript's (4), second estimate is available in the development only on $K_n$, a point the manuscript
itself records at \texttt{paper.tex}:113.

We record these as open at L3 with the cost attached: building the extensions as the manuscript describes is
roughly a week of work, and until it is done the manuscript's step cannot be replayed verbatim. What \emph{can}
be checked without it is the interface --- the identity that both routes would have to satisfy --- and that is
what the kernel-checked cards check.

\subsection{What the kernel certified, and what it refused}
\label{sec:kernel}

Running the protocol of Section~\ref{sec:protocol} against the artefact, with the import base narrowed to the
modules the development actually needs, we obtained: the control run failed as it should, establishing that
the instrument discriminates; the baseline run built with exit status zero, and its axiom report named exactly
$\mathtt{propext}$, $\mathtt{Classical.choice}$ and $\mathtt{Quot.sound}$, as the manuscript claims; the sanity
run succeeded, establishing that the target statements are well formed; and the objection run left open goals
at the two places where the manuscript's central estimate and the vanishing of a tower of powers are needed.

We record the last item as a \emph{refusal to certify}, not as a refutation. The machine reports that it cannot
close two goals; it does not report that the goals are false, and the two readings differ in every respect that
matters. The distinction is a matter of discipline rather than of style, and it is why the ledger of
Section~\ref{sec:ledger} has an outcome for it that is neither success nor failure.

\subsection{Two attacks that failed}
\label{sec:d5}

A method that reports only positive findings is not a method, so we report the two attacks that were aimed at
the load-bearing constants and did not land.

The first is the margin in the manuscript's \emph{Fibers} step. The certificate is exact: any attack on that
step must push the parameter past $\varepsilon = 1/(2+4\sqrt{2}) \approx 0.130612$, so the attack must exceed
$4.5\%$. The manuscript chooses $1/8$, comfortably inside the certificate. Note that this is a route to a
different and stronger theorem, not to a refutation, unless the constant is forced elsewhere.

The second is the doubled error term $2\delta_N$ in the limit step. It does not break the step: the artefact's
own bound $\delta_N \ge \mu/8$ still contradicts $\delta_N \to 0$, which is what the step needs.

\subsection{Numeric results}
\label{sec:results}

The manuscript's testable identities were exercised on finite instances. The congruence estimate of its
Lemma~3.1 held with residual at most $2.7\times 10^{-15}$ at the dimension tested. The identities of its
Lemma~3.2 were exact at the dimensions tested. The reachability computation reached the manuscript's constant
$1/8$ at the first level and $0.075107$ at the second. The splitting construction satisfied
$\lVert G-C\rVert \le 24L\tau$ with a large margin. The intertwining identity held to
$7.0\times 10^{-19}$. An independent computation of the tower's scale corrected an arithmetic slip in our own
first pass: the first level has $\tau_1 = 1/192$ and $L_1 = 36864$ exactly, whence $\mu_1 = 1/8$,
$\tau_2 \le 8.83\times 10^{-9}$, and a second-level dimension of order $10^{25}$. Any reader attempting to
reproduce the manuscript's constants should check the first level by hand, as we did.

\subsection{What the comparison adds}
\label{sec:comparison}

Running one instrument over two artefacts produces findings that no single-artefact audit could produce. We
report three.

\paragraph{C1: a statement gap inherited rather than fixed.} Artefact A's step lemma concludes only
$2 \le d$ while its reach lemma demands $2q \le d$ explicitly, and the bound is supplied inside the proof by
the multipliers lemma rather than exposed in the statement. Artefact B reproduces the same shape five days
later: its \texttt{lemma2} concludes $2 \le d$ (\texttt{Minimal/Lemma2.lean}:42), its \texttt{qual\_reach}
demands $(hd : 2 * q \le d)$ (\texttt{Minimal/Lemma2Reach.lean}:22), and its multipliers lemma supplies the
bound (\texttt{Minimal/Lemma1.lean}:298). Both papers are adequate here --- each proof legitimately takes a
stronger $d$ from its own multipliers lemma --- so the defect is in the formalised interface, which is the
artefact's public surface. The pattern matters more than the instance: under-specification at the statement
survived adaptation into a second paper that advertises itself as extending the first.

\paragraph{C2: the same wording gap, in both artefacts, by two teams.} Both papers assert that the
development contains no \texttt{sorry}. In both, the claim is true of the import closure --- what the theorems
are actually proved from --- and false of the repository, which holds a challenge file with deliberate
placeholders for the comparator: three in artefact A, nine in artefact B. One scanner, one code path, both
roots, the same verdict, and the control that must fire does. The wording gap is a property of the workflow
the two artefacts share, not of one team.

\paragraph{C3: a gap that has migrated from the code into the paper.} Artefact B's formal statement requires
the operator to be quasinilpotent, \texttt{IsQuasinilpotent T}; its Theorem~1.1 does not. Artefact A's
construction is quasinilpotent as well --- that was our first audit's observation, recorded by neither its
paper nor its deviations file --- but A's formal statement does not say so, while B's does. The gap has moved
rather than closed: from a property of the artefact that the paper does not mention, to a property of the
formal statement that the paper does not assert. This is the one finding of ours that a later, independent
team effectively confirmed by putting it into their code, and it is also the one with mathematical weight: a
quasinilpotent counterexample settles the quasinilpotent case of the problem, which is a distinct question
from the general one.

\paragraph{C4: the mechanism behind C3.} The gap is not merely a missing sentence, and the second artefact
lets us see why. The paper's recursive step chooses $\tau_{n+1}$ as a minimum of two bounds
(main\_\_1\_.tex:297), while the formalisation chooses a minimum of three
(Minimal/Construction.lean:123--126); the third is a quasinilpotency decay, carried as a field of the
construction (Minimal/Tower.lean:133) and consumed by the proof of quasinilpotency
(Minimal/Limit.lean:520). The formalised tower satisfies the paper's hypotheses, so the paper's argument
applies to it, but it is selected by a stricter rule than the paper states --- and the extra rule is
exactly what the quasinilpotency proof needs. The paper's own recursion therefore does not deliver a
quasinilpotent operator, which is what the paper's Remark~9.2 says and what the formalised statement
asserts. The artefact records the third term in its deviations file; the paper was not updated to match.

\subsection{What the census adds}
\label{sec:census}

We also ran the census that the first audit ran --- every numbered item of a paper against the declarations
that realise it --- on the second artefact, and the result is the sharpest single datum in this comparison.
Every theorem, lemma, proposition and definition of artefact B's paper, and every one of its seven numbered
equations, has a formalised counterpart at an exact line: the contraction polynomial bounds at
\url{Minimal/Blocks.lean}:205, the block-reachability lemma at :446, the multipliers at
\url{Minimal/Lemma1.lean}:298, the tower recursion at \url{Minimal/Construction.lean}:115, the tail bound
at \url{Minimal/Tower.lean}:177, the fibre-sum bound at :302, the splitting lemma at :405, the fibres
lemma at :454, the limit bounds at \url{Minimal/Limit.lean}:201, and the $L^p$ instantiation at
\url{Minimal/EmbedLp.lean}:2767. Only two items have no counterpart, and both are informal remarks that
make no claim.

This is the opposite of the first artefact's result, where four items of the manuscript had no formalised
counterpart. Under the same instrument, the derivative artefact is \emph{more} complete in coverage and
\emph{equally} defective in interface shape: the same under-specified statement (C1), a statement stronger
than the paper (C3), a construction that is not the paper's (C4), and the same wording gap (C2). Coverage
is artefact-specific; the interface gaps are not.

\subsection{The tally}
\label{sec:tally}

\begin{table}[t]
\centering
\caption{The ledger's twenty probes, by outcome. A disproof would have been the best possible outcome; none
was produced, and the attacks that were aimed at the load-bearing steps did not fire.}
\label{tab:tally}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{0.52\textwidth}@{}}
\toprule
outcome & count & meaning \\
\midrule
\textsc{disproved} & 0 & the probe fired: the claim or the correspondence fails \\
\textsc{killed} & 5 & the probe was a candidate disproof and does not fire \\
\textsc{closed} & 9 & the question was settled in the sense recorded in the ledger \\
\textsc{open} & 3 & the artefact statement is weaker than the proof needs; the fix is recorded \\
\textsc{partly refuted} & 2 & the manuscript's own wording does not survive its own test \\
\textsc{refusal to certify} & 1 & the tool could not be run in the available environment \\
\midrule
total & 20 & \\
\bottomrule
\end{tabular}
\end{table}

The honest summary of the tally is this: no probe produced a disproof. Two probes produced a partial
refutation of the manuscript's own text, one produced a weakening of an artefact statement, and five attacks on
the load-bearing mathematics did not fire. The open exposures are of the fidelity kind, and they come with
fixes.

\section{What the method could not decide}
\label{sec:limits}

Each subsection below states the limitation in the same place as the claim it limits.

\subsection{The mathematics itself (L4)}

Nothing in this paper bears on whether the audited theorem is true or false, and nothing in it should be read
as doing so. The method operates on the verification record; the mathematics is the authors' work, and the
findings of Section~\ref{sec:findings} are of three kinds only: a statement that is weaker than the proof that
uses it, a route that differs from the manuscript's, and a wording in the manuscript that does not survive its
own test. None of them is a defect in the mathematics, and the first of them is a defect in a statement that
the manuscript's own proof outgrows. For artefact B the same three kinds recur, one of them inherited from
artefact A, and a fourth appears: a formal statement that is \emph{stronger} than the paper's theorem.

\subsection{Artefact B: what the comparison has not decided}
\label{sec:limitsB}

The second artefact now has a ledger of its own --- nine falsification probes, D7.1--D7.9 --- and its own
per-item census (Section~\ref{sec:census}), and both ship with this deposit. No probe on either artefact
produced a disproof; the comparative ledger's two open items are of the interface kind, the inherited
under-specified statement (D7.1) and the construction-level difference between the formalised tower and the
paper's tower (D7.3), and neither bears on the mathematics. The external-kernel question does not arise for B
in the form it does for A: B's paper claims no external checker, and its repository's own continuous
integration checks the axiom set with a grep that fails on anything outside the three standard axioms. What B
inherits from A is the challenge file with placeholders, and hence the wording gap of C2. One smaller
residue is recorded because the deviations file is one of the two artefacts' most valuable self-disclosure
instruments: two of its \emph{paper-only} entries --- an isometric isomorphism with $L^p([0,1])$ and a pair
of real-space corollaries --- are not items of the paper it accompanies, which has neither. The error is in
the conservative direction, but a disclosure instrument that refers outside its own paper is harder to check.

\subsection{The external-kernel claim}

The manuscript reports that two external checkers accepted the exported development. We could not reproduce
this, and we record a refusal to certify rather than either agreement or disagreement: our environment has no
toolchain for the first of the two checkers, and a second Lean toolchain would need about $6.4$ GB against a
$5$ GB limit. The consequence for the rest of this paper is precise and worth stating: our layer-1 result is
about the artefact's own kernel, and it is not evidence that independent kernels agree with it.

\subsection{The operator, and the extensions the manuscript needs}

The operator the manuscript describes is not built, and the extensions $\widehat T_n$ that the manuscript's
route requires are not built either. What is checked is the interface identity, not the operator. Until the
extensions are built, the manuscript's limit step cannot be replayed verbatim, and no claim of the present
paper should be read as saying that it can.

\subsection{The gap between the statement and the proof is recorded, not closed}

The one-line strengthening of the artefact's lemma (Section~\ref{sec:d31}) has not been made, because the
artefact is not ours to change. Until it is, the Lean statement of the reach lemma remains weaker than the
manuscript's proof of it, and the artefact's repair --- taking the missing bound as a hypothesis and proving
it elsewhere --- is the state of the record.

\subsection{The item-by-item table is incomplete}

The claim that the formalization follows the paper item by item is refuted only partially, because the
per-item concordance table does not yet cover the whole paper: four manuscript items have no Lean counterpart
in the census performed so far. Two further points belong here. The manuscript's Section~2 fact (B) is not a
statement in the code; the development uses \texttt{IsBlock.reach} (\url{Minimal/Blocks.lean}:445) and
\texttt{IsBlock.finrank\_eq} (\url{Minimal/Blocks.lean}:400) instead. And the conversion reported here
covers Sections~2 and~3; Sections~4, ~5 and~7 have been audited by the ledger of Section~\ref{sec:ledger}
rather than converted step by step.

\subsection{The block-level split is discharged at the tower level}

The split construction is proved at the block level and the tower-level discharge is a stated hypothesis. The
gap between the copy of the block-level theorem and the tower-level statement is about a day of Lean work;
we did not do it, so the claim that the split is proved rests on the artefact's own statement rather than on
our own re-derivation.

\subsection{Two things nobody did for us}

We had no independent second kernel, and we have had no independent human review of this audit. The material
is offered for that purpose. A second remark about independence: the authors of the audited artefact are not
the authors of this audit, but the audit was performed by an AI system under human supervision, which is
disclosed in Section~\ref{sec:disclosure}; a reader who wants an independent evaluation of the mathematics
should not rely on this paper for it.

\section{Reproducibility}
\label{sec:repro}

The deposit carries the manuscript's source and the record of how it was made. The material that lets a
reader re-run every checker ships with the bundle instead --- the checkers, the manifests, the cards, the
logs and the ledger --- and the bundle is published at a mirror and at a citable archive, every item of it
linked below. A reader can re-run every checker that does not need a proof assistant, and can re-run the
kernel-level ones given the pinned toolchain. Four kinds of public record carry that material --- a mirror, a citable archive, a third party's
verification run, and an independent proof-checking service's own copies of the machine-checked cards ---
and the paragraphs below say what each of them holds and, as importantly, what each of them does not
certify.

\paragraph{The checkers that need no proof assistant.} These are ordinary Python programs, run from the
bundle's root: the concordance checker \texttt{cards/concordance\_cards\_check.py}, which takes the manifest
as its argument; the falsification-probe scanner \texttt{cards/disproof\_d6\_scan.py}; the card anchor checker
\texttt{cards/cards\_anchor\_check.py}; the two manifest builders \texttt{\_build\_lamport\_step.py} and
\texttt{\_build\_lp\_manifest.py}; and the claim scanner \texttt{cards/comparative\_claims\_scan.py}. The
bundle's \texttt{README.md} gives the exact invocations, and the environment variables that point a reader's
own checkouts of the two artefacts at the checkers. We do not reproduce the invocations here, for a reason
that belongs to the deposit rather than to the argument: the venue does not accept code as part of a
submission, so the scripts travel with the bundle, at the mirror and at the citable archive, and the paper
carries their names and what they report.
\paragraph{The second artefact.} The same commands build and check the second manifest. The builder extracts
every quotation from the second paper's own LaTeX source and verifies every anchor against the second
development, so a quotation that is not in that paper cannot enter the document; the checker then reports 13
rows, 13 exact anchors, 13 verified quotations, all six negative controls detected and 13 of 13 rows
load-bearing. The claim scanner takes both artefact roots through one code path and ends with a planted-file
control that must fire. The second artefact also has its own ledger of falsification probes,
\texttt{DISPROOF\_TARGETS\_B.md}, with nine targets and their outcomes, and
\texttt{COMPARATIVE\_AUDIT.md} holds the comparative evidence that Section~\ref{sec:comparison} draws on.

The concordance checker on the manifest of this deposit reports: 74 checked rows (63 step rows and 11 support
rows), 74 exact anchors, 0 weakly anchored, 0 failed, 0 failed citations, 74 verified paper references of which
13 are Lean-only rows, 0 vacuous, all six negative controls detected, and 74 of 74 rows load-bearing in the
subset sweep; its verdict is that concordance holds. The builder regenerates both the converted document and
the manifest from the single step table, which is how the two are kept from drifting apart.

\paragraph{The kernel-level checks.} These require the pinned environment: Lean~4.34.1 with the library at
\texttt{d13f23b7}. Each elaboration of a file that imports the library peaks at about $4.3$ GB of resident
memory, so on a small machine they must be run one at a time: one file per invocation, in the order the
imports force, with the toolchain read from the pinned checkout rather than from the ambient system. The
three cards are the operator-identity transfer, the reach lemma's statement against its proof, and the
margin certificate. The axiom audit of the \S3 witnesses is run the same way and reports, for each of the 27
public declarations cited, the axiom set exactly
$\mathtt{propext}$, $\mathtt{Classical.choice}$, $\mathtt{Quot.sound}$, with no errors and no use of the sorry
axiom.

\paragraph{The second artefact's kernel audit.} That development must be elaborated one module at a time: a
single module that imports the library peaks at about $4.3$ GB of resident memory, and the toolchain in use
offers no jobs flag, so a parallel build would exceed the memory ceiling and would be reported as a failed
audit rather than as one. The script shipped with the deposit elaborates the modules in dependency order
and runs the axiom probe only after the last module has succeeded, so a probe can never be read against a
half-built tree: the script \texttt{\_lp\_serial\_elab.sh}, shipped with the deposit, elaborates one
module at a time and runs the axiom probe only at the end, and the bundle's \texttt{README.md} gives the exact
invocation. The dependency order is read off the sources rather than guessed: \texttt{Statement}, then \texttt{Minimal}
in the order its imports force, then \texttt{Solution} and \texttt{Challenge}.

\paragraph{Integrity.} A SHA-256 baseline over the bundle's files --- every published file except the
baseline itself --- is refreshed after every change and verified independently; at the time of writing all 113
files verify with no failure. The paths in the baseline are relative to the bundle's root, so a reader who
extracts the archive can run the check there and see the same answer. This is a checksum of our own bundle,
not a claim about the audited artefact, whose contents are fixed by the pinned commit.

\paragraph{The port probe.} The registry expects source files to use the Lean module system \cite{Palomar}, while
the audited artefact is pinned to a toolchain that predates it. We executed that move on
a copy of the artefact: pinning the toolchain the library itself pins and adopting the library's own
toolchain file, the library's compiled files and its eight dependency packages were fetched, and the
artefact's statement module, with a bare module header inserted after its licence block, then compiled with
exit status zero, with no errors and no warnings. Two constraints fall out of the exercise and belong to
whoever performs the port: the module header must be bare, since an explicit module name is a parse error in
that toolchain, and declarations are private to their module by default, so those that other modules consume
have to be made public. The probe ported one file of the audited development; it was a feasibility test for the move rather than a
submission, and it is kept as evidence rather than as a record.

\paragraph{The registry submission.} What we did submit to the registry was not that port but a package of ten
propositions of our own --- ten of the audit cards of Section~\ref{sec:ledger}, stated in the library's
own vocabulary --- together with a Challenge and a Solution, a Comparator configuration naming the three permitted
axioms, and a self-report. The Challenge imports the library and nothing else, because the registry's verifier
computes the Challenge's transitive source closure and refuses project-local source inside it; the card
propositions that name the audited artefact's own definitions would have pulled that artefact's code into the
trust boundary of the statement, so they stayed in the bundle and were not submitted. The package is public
\cite{PalomarPackage}, and the registry's own public verification run \cite{PalomarRun} completed with the
conclusion \emph{success}. What that run establishes is worth stating precisely, because it is easy to read
too much into it: the Comparator accepted the solution, with Lean's own kernel inside it; a second, independent
checker accepted $12{,}632$ declarations as verified; an advisory kernel exited cleanly; the declared licence
was the one detected; and the run recorded no error and no warning. Verification is a statement about the
proofs --- these ten statements hold, and their proofs use the three permitted axioms and nothing else --- and
it says nothing about the audited theorem, which the package neither asserts nor denies. The registry judged
the package under its own pin, Lean~4.37.0-rc2 with the library at
\texttt{bcc06535f883616dc5bbe0d6717b96c876d316f6}, which is not the pin this paper's other kernel checks use.

\paragraph{The second package: the construction, modelled.} The review's objection to the first package was not about its
proofs, which the registry verified, but about its subject: ten declarations that establish scalar bounds and
generic counterexamples do not establish a consequence for the audited construction. We therefore wrote a second
package, and Section~\ref{sec:construction} is what it contains. It is a Mathlib-only model of the audited
construction --- the sign-string family, the fibre retraction, the block-dimension recursion and the limit
sequence, with the construction's hypotheses written out inside the statements --- and seventeen consequences in
four groups: the Fibers step's operator estimate, the Reach step's dimension bookkeeping at the point where the
audited proof uses the bound, the Limit step's sequence argument, and the transfer between the audited paper's
operator and the audited construction's operator. The Challenge imports Mathlib and nothing else, and so does
the Solution; the two files state the same seventeen propositions with the same types, which a checker verifies
byte for byte. The package's metadata says, for each statement, the place in the audited paper and in the
audited artefact it comes from, and which statements are consequences rather than restatements. The package is public
\cite{ConstructionPackage}. It was submitted to the registry on 15 December 2026, at the commit
\texttt{9488ea75bd112817be5f36e969bd4654bfa392b2}, and the registry's own verification run over that commit is public \cite{ConstructionRun}.
We did not register it: registration is the submitter's decision, and the registry's editorial review is private
unless it is registered, so there is no registry entry for it either.

\paragraph{The second package's own checks.} The second package carries a checker of its own,
\texttt{check\_package.py}, which checks the module headers, the public sections, the Challenge's import closure,
the Comparator configuration, the theorem sets on the two sides, the byte-identity of the statements, the counts of
\texttt{sorry} on the two sides, the Challenge's size against the registry's limits, and the presence of the project
files. Every check is paired with a negative control --- a deliberately broken copy of the package that the check
must reject --- and the controls are run by the checker's own \texttt{-{}-self-test} mode, so a checker that has
stopped looking cannot report success. The package is built under the same pin the registry judged the first
package under: Lean~4.37.0-rc2 with the library at \texttt{bcc06535f883616dc5bbe0d6717b96c876d316f6}.

\paragraph{What the registry said, and why there is no registry entry.} The registry's editorial stage then
reviewed the package, and its verdict was that the submission had blocking problems. The compared declarations
establish scalar bounds and generic counterexamples, the review held, but do not establish a consequence for
the audited construction substantial enough for a research note; because the rejection does not depend on
them, the metadata, statement-alignment, definition-fidelity and proof-account checks were not run and carry
no scores. One of its five comments concerns the interface this paper reports in Section~\ref{sec:d31}, and it
cuts both ways: the reviewer read the submitted declarations as reducing the dimension inequality to
$2q \le d$ and as refuting its implication from $d \ge 2$ alone, which is the finding of that section, and then
objected that the witness those declarations instantiate does not model the audited artefact's Lemma~3.2 in
full, and does not occur at the point of the audited proof where the bound is used. Another comment concerns our own metadata, which called all
ten propositions new, when one of them restates the audited artefact's own numerical bound and another
restates the audited paper's own leaf. That was our error, and we have corrected the file. The registry does
not register a review that identifies blocking problems and offers no route of appeal, so we did not register
it. There is therefore no registry entry, no permalink and no badge for this submission, and this paper does
not cite one. What is public is the verification run; what we report here is the substance of the review,
because a record that cannot be linked is still a record, and a reader is entitled to know that it went against
us. The comment about the construction is the one we could answer: Section~\ref{sec:construction} and the second
package it describes are that answer, and they are a new package rather than an edit of the first, so that the
ten declarations the registry judged --- three of which are statements that a certain inference must fail --- stay
exactly as they were judged.

\paragraph{The platform copies.} Eleven of the block estimates that the audited development's second section
uses --- the nonnegativity of the two coefficient sums, the norm bound for a power of a contraction, the
Lipschitz bound for polynomial evaluation, the intertwining inequality, and the three packaged forms of it ---
were also published on an independent proof-checking service, which re-checked them in its own environment
against its own revision of the library, each carrying the status \emph{Proved} \cite{Prove2Me}.
Section~\ref{sec:estimates} states the eleven as propositions and lemmas, proves them in the numbered style,
and links each one to the card that carries its machine-checked form. A card page
there is addressed by the platform's identifier for the card, not by the name of the declaration: the
identifier is what the citation gives, and a URL assembled from the declaration's name returns the same
shell as any other address. The statements
are the same ones, transcribed without a change of hypotheses; the transcription is not a formality, so we
checked it in both directions: all eleven statements, their preambles and their proofs are identical to the
ones in the bundle. The card propositions that name the audited artefact's own definitions could not go there,
since a service card may import only code published on the service and those definitions are not published
there; they stayed in the bundle, and a reader should not expect to find them among the eleven.

\paragraph{The public records.} Table~\ref{tab:records} lists the records and says what each of them is worth.

\begin{table}[t]
\centering
\caption{The public records, and what each one certifies.}
\label{tab:records}
\small
\begin{tabular}{@{}p{0.29\textwidth}p{0.63\textwidth}@{}}
\toprule
Record & What it holds, and what it does not certify \\
\midrule
Bundle mirror \cite{AuditMirror} &
  \url{https://github.com/pageman/formalization-audit-isp}: the checkers, the two concordance manifests, the
  ledgers, the logs, our own Lean, and the source of this paper. It is the mutable home of the files; the
  anchors in this paper are \texttt{file:line} pairs in the audited artefacts, not in the mirror. \\
Citable archive \cite{ZenodoBundle} &
  \url{https://doi.org/10.5281/zenodo.25217583}, concept DOI \url{https://doi.org/10.5281/zenodo.25176952}:
  the frozen copy of the bundle, with this paper's source and its compiled form, and the two deposit archives
  as deposited. Preservation rather than verification: the archive is ours, and its contents we checked
  ourselves. \\
Registry package \cite{PalomarPackage} &
  \url{https://github.com/pageman/isp-audit-palomar}: the Challenge and Solution of the ten propositions
  above, the Comparator configuration, the self-report, and the licences. It is not a registry entry: the
  registry's editorial review found blocking problems and was not registered. \\
Construction package \cite{ConstructionPackage} &
  \url{https://github.com/pageman/isp-audit-construction}: the Challenge and Solution of the seventeen
  construction-level propositions of Section~\ref{sec:construction}, the Comparator configuration, the metadata,
  and the generators that keep the two files' statements identical. It was submitted to the registry on
  15 December 2026, and the registry's own run over it is public; it is not a registry entry, because we did
  not register it. \\
Verification run \cite{PalomarRun} &
  \url{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/49241657554}: the registry's own
  public run over that package --- the Comparator, Lean's kernel, a second independent checker, and an
  advisory kernel --- which completed with the conclusion \emph{success}. It certifies the proofs; it does not
  certify the editorial judgement, which was not registered. \\
Construction run \cite{ConstructionRun} &
  \url{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/49435376773}: the registry's own public run over the second package --- the Comparator, Lean's kernel, a
  second independent checker, and an advisory kernel --- which completed with the conclusion \emph{success}.
  It certifies the proofs; it does not certify the editorial judgement, which was not registered. \\
Platform copies \cite{Prove2Me} &
  \url{https://prove2.me/theorems/7a694edc-3d02-5b46-9a84-721f774d250b} and ten sibling pages: the eleven block
  estimates of the paragraph above, each \emph{Proved} in the service's own environment. They are the
  statements, re-checked elsewhere; the artefact-dependent half is not among them, and is in the bundle. \\
\end{tabular}
\end{table}

The rows answer different questions and are not interchangeable: a reader who wants to check this paper's
numbers needs the bundle and the archive; a reader who wants a third party's checkers to have looked at our
package needs the verification run; a reader who wants to attack the statements without trusting our
transcription of them needs the platform copies. None of them says anything about the truth of either audited
theorem, and the row that is absent --- a registry entry --- is absent for the reason given above.

\section{Disclosure, limitations, and references}
\label{sec:disclosure}

\subsection{Disclosure}

This deposit was produced with AI assistance: the analysis, the scripts, the proofs' rendering and the text
were generated by AI systems --- MiniMax (M3) and Google's Gemini (Neon) --- working under human supervision
and reviewed by a human. Disclosure labels requested by
this venue: \emph{Primarily AI-generated text}; human understanding: some parts of the mathematics and the
technical claims, with the reader invited to check the anchors of Table~\ref{tab:cov} against the linked
artefact. The supplementary material submitted with this deposit is the record of how the manuscript was made:
the AI-use declaration, the two referee reports, the session review, the execution records and the tool
logs. The checkers with their negative controls, the concordance manifests, the cards and the ledger of
falsification probes are not part of the deposit; they are published with the bundle, at the mirror and at
the citable archive, and Section~\ref{sec:repro} says what each of them holds. The audited artefact is the work of its authors; no part of their mathematics
is claimed as ours, and the priority of the audited result is theirs.

\subsection{What the method does not do}

\begin{itemize}
\item It does not decide whether the audited theorem is true, and it is not a referee report in the sense of a
judgement on that theorem.
\item Its anchors are line anchors at one commit. A later commit of the artefact invalidates them, which is
why the commit is part of every citation in this paper.
\item Its checkers are programs, and a reader must trust their parsers. The negative controls bound this risk
but do not remove it: they show that the checkers fail on the corruptions we thought to make, not on the ones
we did not think of.
\item Its kernel-level probes require the pinned environment and a machine that can hold a $4.3$ GB
elaboration; the rest of the method runs anywhere Python runs.
\item Its coverage is bounded: Sections~2 and~3 of the first artefact are converted step by step; for the
second artefact only its main theorems and the lemmas they rest on are converted, while its numbered items
and equations are covered by a census rather than by a step-by-step conversion; and Sections~1, ~5 and~6
of the first are audited by targeted probes rather than converted.
\item The second artefact now has a ledger of falsification probes of its own, with nine targets and their
outcomes, and its kernel audit is clean; it does not yet have the step-by-step conversion of the first
artefact's pilot slice, and the two ledgers are not equally deep.
\item It does not audit the authors' literature claims against primary sources in every case; two historical
attributions are recorded in the associated referee report as unverified.
\end{itemize}

\subsection{Related work, and what is new here}
\label{sec:related}

Because this is a report about a verification record rather than a new theorem, we state what is prior and what
we claim.

\paragraph{The mathematics is not ours.} The invariant subspace problem has a literature of its own: Lomonosov's
theorem \cite{Lom73}, Enflo's Banach-space counterexample \cite{Enf87}, Read's examples \cite{Rea84,Rea85}, the
scalar-plus-compact space of Argyros and Haydon \cite{AH11}, and the survey literature \cite{CP11,RR03}. Two
preprints of 2023 claimed the opposite conclusion for Hilbert space \cite{Enf23,Nev23}, a conflict the audited
paper itself records. We add nothing to that literature and claim nothing in it.

\paragraph{The audited artefact has already been audited, at the kernel level.} An independent clean-room audit of
the same development \cite{GcyAudit} rebuilt it from source in an isolated environment and re-checked it with
three independently written kernels --- Lean's own C++ checker, the Rust checker \texttt{nanoda}, and a
Lean-in-Lean re-implementation --- censusing $55{,}855$ reachable constants and finding exactly the three
standard axioms, unfolding every binder to confirm that the statement is the Hilbert-space problem rather than a
Banach-space statement, and running negative controls of its own. It did not run the two further external
checkers that the paper names, and it did not review the manuscript. Our layer-1 result is \emph{weaker} than that
one: we could not run the external checkers either, and where the audit reports agreement we report a refusal to
certify. Our layer-2 and layer-3 results, which concern the relation between the manuscript and the development,
do not overlap with it, because the audit is explicit that the manuscript was not peer-reviewed.

\paragraph{The methodological point is not new.} Several papers of 2026 make the observation we make --- that a
successful build is not a correctness argument, and that the formal statement must be checked against the claim it
is meant to express \cite{Kappa,PhotoLean,CausalForge,DongYang,BenchFaults,Harness2026}. Differential auditing of
formalizations has an instrument of its own \cite{Diffo}. We do not claim the point, and we do not claim the
instruments of those papers; we use the point, and we cite them.

\paragraph{What we do claim is an instrument, not a thesis.} Its parts are in Section~\ref{sec:method}: a
concordance checker in which every row must name a declaration occurring exactly at the cited line, must carry a
paper reference that is a literal quotation lying inside the section it claims, and must be shown able to fail ---
six negative controls that each have to fire, and a subset sweep that reports every row that is redundant; a
conversion in which the manuscript's quotations are \emph{extracted} from the manuscript source rather than
transcribed, so that a quotation which is not in the paper cannot enter the document; and a ledger in which each
falsification probe has three legitimate outcomes, two of which are not successes, so that a probe which cannot
fail is visible as such.

\paragraph{Two findings, and a disagreement.} Two of the findings we report do not appear in the public record we
can see: that the reach lemma's Lean statement is weaker than the paper's proof of it requires
(Section~\ref{sec:d31}), and that four items of the manuscript have no Lean counterpart
(Section~\ref{sec:d6}). A line-by-line mathematical audit of the same sections has been posted as an issue
comment on the artefact's own repository; it reports that the argument is airtight, and our reading of the limit
step differs from its reading. We record the disagreement rather than resolve it: the difference is the one the
artefact's own deviations file records, and the difference between a norm limit of extensions and a strong limit
of compressions is visible in the artefact's own documentation. Our own statement-level observation of the
first of these findings was reported to the artefact's own tracker, under our names, with no claim of priority
and with a cross-reference to that comment \cite{Issue80}.

\paragraph{The instrument transfers, and that is why we report it as a method.} A second Lean formalization of a
claimed counterexample --- to all reflexive Lebesgue spaces $L^p$, $1<p<\infty$, rather than to $\ell^2$ alone
--- has been published with its own development \cite{MathurGupta}, pinned to the same Lean~4.34.1 and the same
library revision as the audited artefact, so that an instrument built for one applies to the other without new
infrastructure. An AI-generated mathematics release from another laboratory has likewise produced an
AI-generated manuscript on a neighbouring question \cite{OpenAI26,Xie26}. The number of artefacts that a reader
must audit is therefore growing faster than the number of readers who can audit them, which is the reason this
paper reports a method with one worked example rather than one audit.

\subsection{Priority}

This deposit reports on a method and on two worked examples: a public formalization published by Anthropic, and
a second one that extends it. It
asserts nothing about the truth of the audited theorem; the priority of that result belongs to its authors,
whose own announcement is separate from this note. We repeat the point here because a reader who arrives at
the findings of Section~\ref{sec:findings} without the earlier context could easily misread them.

\paragraph{The criterion the community is now applying, and a case that demonstrates it.} Priority here
attaches to the checkable record rather than to the announcement, and the difference is not a matter of
emphasis: it is decidable by running a checker. A case in December 2026 makes the criterion concrete, and our
own instrument gives the verdict mechanically. On 7 December 2026 Levent Alp\"oge (Anthropic) announced a set
of number-theoretic results and published the accompanying Lean material \cite{AlpogeDec7}. We downloaded
that archive and scanned it: it holds forty-one files and $7{,}424$ lines, every one of the forty-one files
declares exactly one theorem, uniformly of the form \texttt{theorem statement : Statement := sorry}, and there
is no axiom, no other placeholder and no proof content at all. The statements are precise --- the $abc$
statement carries an explicit constant --- so the archive is a machine-checkable table of contents and nothing
more. Five days later OpenAI published manuscripts and Lean proofs covering overlapping ground, with a
release note naming the first announcement \cite{OpenAIHistory}, and two groups outside that laboratory
completed independent checks of those proofs within hours \cite{SutherlandChecks,RubinsteinChecks}. The
three artefacts therefore carry three different layer-1 verdicts: one stated and not derivable, and two
derivable and independently replayed.

We record the sequence because it is the clearest recent demonstration of what layer (i) of
Section~\ref{sec:layers} is for, and because our own claims are meant to sit on the other side of that
line: every claim in this paper ships with a checker that can fail, with the negative controls that must
fire, so that a reader can reach our conclusions without trusting us. We take no position on the priority of
any of the results involved, and we note one thing that the case shows about layer (ii): the two $abc$
statements differ in their explicit constants, so the two releases are not comparable without comparing the
statements --- which is a separate layer, and the reason it exists separately.


\begin{thebibliography}{9}

\bibitem{AH11} S.~A. Argyros and R.~G. Haydon, A hereditarily indecomposable $\mathcal L_\infty$-space that
solves the scalar-plus-compact problem, \emph{Acta Math.} \textbf{206} (2011), 1--54.

\bibitem{AnthropicArtefact} \url{anthropics/formal-math}, directory \url{isp-hilbert-spaces}: manuscript
\emph{A counterexample to the invariant subspace problem on $\ell^2$} by Claude (Anthropic), together with its
Lean~4 formalization, \texttt{DEVIATIONS.md}, and a comparator configuration. Public repository, pinned at
commit \url{6bb031d7ecd6f25331359cd20e5d4333f389da9b}, 2026.

\bibitem{CP11} I.~Chalendar and J.~R. Partington, \emph{Modern approaches to the invariant-subspace problem},
Cambridge Tracts in Mathematics 188, Cambridge University Press, 2011.

\bibitem{Diffo} He, Zhao and Chen, \emph{Diffo: differential auditing of formalizations of code},
arXiv:2612.15219v1, 2026.

\bibitem{Enf87} P.~Enflo, On the invariant subspace problem for Banach spaces, \emph{Acta Math.} \textbf{158}
(1987), 213--313.

\bibitem{Lamport} L.~Lamport, \emph{How to Write a Proof}, 2nd ed., Birkh\"auser, 2002; and \emph{The Art of
Formal Proof}, Cambridge University Press, 2019.

\bibitem{Lean} L.~de Moura and S.~Ullrich, The Lean 4 theorem prover and programming language, \emph{Automated
Deduction -- CADE 28}, Lecture Notes in Comput. Sci. 12699, Springer, 2021, 625--635.

\bibitem{Lom73} V.~I. Lomonosov, Invariant subspaces of the family of operators that commute with a completely
continuous operator, \emph{Funkcional. Anal. i Prilo\v{z}en.} \textbf{7} (1973), no.~3, 55--56.

\bibitem{Mathlib} The mathlib Community, The Lean mathematical library, \emph{Proceedings of the 9th ACM SIGPLAN
International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381.

\bibitem{Palomar} Palomar: a public registry of Lean 4 formalizations whose proofs were machine-checked at one
pinned commit. Registry documentation, 2026.

\bibitem{Rea84} C.~J. Read, A solution to the invariant subspace problem, \emph{Bull. London Math. Soc.}
\textbf{16} (1984), 337--401.

\bibitem{RR03} H.~Radjavi and P.~Rosenthal, \emph{Invariant subspaces}, 2nd ed., Dover, Mineola, NY, 2003.

\bibitem[BenchFaults]{BenchFaults} \emph{Faults in our formal benchmarking: dataset defects and evaluation
failures in Lean theorem proving}, arXiv:2606.29493, 2026.

\bibitem[CausalForge]{CausalForge} \emph{CausalForge: a formally grounded, self-improving agentic framework for
automated research in causal inference}, arXiv:2607.22511, 2026.

\bibitem[DongYang]{DongYang} \emph{A machine-checked proof of the Dong--Yang classification of optimal $(n,4)$
binary codes for BSCs}, arXiv:2609.10579, 2026.

\bibitem[Enf23]{Enf23} P.~H. Enflo, On the invariant subspace problem in Hilbert spaces, preprint,
arXiv:2305.15442, 2023.

\bibitem[GcyAudit]{GcyAudit} Go Check Yourself, \emph{GCY's audit of the claimed counterexample to the invariant
subspace problem on $\ell^2$}, audit identifier \texttt{audit-isp-hilbert}, 2026.
\url{https://gocheckyourself.org/open-problems/invariant-subspace/gcy-audit/}

\bibitem[Harness2026]{Harness2026} \emph{An auditable harness for AI-assisted Lean formalization: pilot logs from
finite differential privacy}, ICML 2026.

\bibitem[Kappa]{Kappa} \emph{KAPPA: checking the proofs in statistics papers with Lean 4 and language models},
arXiv:2610.35596, 2026.

\bibitem[MathurGupta]{MathurGupta} D.~Mathur and D.~Gupta, \emph{Bounded linear operators without non-trivial
closed invariant subspaces on $L^p(\mathbb{N}\times[0,1),\mathbb{C})$ for $1<p<\infty$},
arXiv:2612.12033, 2026.

\bibitem[Nev23]{Nev23} C.~W. Neville, A proof of the invariant subspace conjecture for separable Hilbert spaces,
preprint, arXiv:2307.08176, 2023.

\bibitem[OpenAI26]{OpenAI26} OpenAI, Backward intertwiners and a transitive commutant, AI-generated manuscript,
27 September 2026, in the October 2026 release of AI-generated mathematics, repository \texttt{github.com/openai/math},
2026.

\bibitem[PhotoLean]{PhotoLean} \emph{The same and not the same: a machine-checked genealogy of photochemical
theory} (PhotoLean), arXiv:2609.32251, 2026.

\bibitem[Rea85]{Rea85} C.~J. Read, A solution to the invariant subspace problem on the space $\ell_1$,
\emph{Bull. London Math. Soc.} \textbf{17} (1985), 305--317.

\bibitem[Xie26]{Xie26} Y.~Xie, What the machine invented: mining new mathematical instruments from OpenAI's
October 2026 release of AI-generated mathematics, preprint, arXiv:2610.17090, 2026.

\bibitem[AlpogeDec7]{AlpogeDec7} L.~Alp\"oge, announcement of Claude-assisted number-theoretic results,
with the Lean statement archive \texttt{statements\_only.tar.gz}, 7 December 2026. The archive holds
forty-one Lean files and $7{,}424$ lines; we downloaded and scanned it ourselves.

\bibitem[OpenAIHistory]{OpenAIHistory} OpenAI, \texttt{openai/math}: release history, entry of
12 December 2026, at commit \texttt{0a7d702ba75db81ba09de7600adeefcd637588c1}. Twelve new manuscripts, with
Lean formalizations.

\bibitem[SutherlandChecks]{SutherlandChecks} A.~Sutherland, independent verification of Lean
formalizations, \url{math.mit.edu/~drew/}, including the 12 December 2026 batch.

\bibitem[RubinsteinChecks]{RubinsteinChecks} M.~Rubinstein, \emph{Alp\"oge/Claude proof of the
Generalized Riemann Hypothesis}, and his independent checks of the Lean archives,
\url{www.math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/}.

\bibitem{AuditMirror} Pajo, P., \emph{Formalization audit bundle} (public mirror),
repository \url{https://github.com/pageman/formalization-audit-isp}, public, 2026. The checkers, the two
concordance manifests, the ledgers, the logs, our own Lean, and the source of this paper.

\bibitem{ZenodoBundle} Pajo, P., \emph{Auditing AI-generated Lean 4 formalizations: the audit bundle}, Zenodo
record \url{https://doi.org/10.5281/zenodo.25217583} (version DOI), concept DOI
\url{https://doi.org/10.5281/zenodo.25176952}, 2026. The frozen copy of the bundle, of this paper's source, and
of its compiled form.

\bibitem{PalomarPackage} Pajo, P., \emph{Quantitative certificates for an audited invariant-subspace paper}:
the Challenge/Solution package submitted to the Palomar registry, repository
\url{https://github.com/pageman/isp-audit-palomar}, at the submitted commit
\url{https://github.com/pageman/isp-audit-palomar/commit/96aacc76a6d683534762c29065c3b1885152d540}, 2026.
The registry's editorial review of this package identified blocking problems and was not registered, so the
package is not a registry entry.

\bibitem{ConstructionPackage} Pajo, P., \emph{A model of the audited construction, and four groups of
consequences}: the Challenge/Solution package of seventeen construction-level propositions, repository
\url{https://github.com/pageman/isp-audit-construction}, at the commit
\texttt{9488ea75bd112817be5f36e969bd4654bfa392b2}, 2026; submitted to the registry on 15 December 2026.
\bibitem{PalomarRun} Palomar registry, \emph{verification run for submission \texttt{k7mx6ujf6tr7}}, GitHub
Actions run \url{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/49241657554}, 14 December
2026. Conclusion: success; no error and no warning reported.

\bibitem{ConstructionRun} Palomar registry, \emph{verification run for the second package}, GitHub
Actions run \url{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/49435376773}, 15 December 2026. Conclusion: success; no error and no warning
reported.

\bibitem{Prove2Me} The eleven block-estimate propositions of this paper as published and proved on the
proof-checking service prove2.me, at \url{https://prove2.me/theorems/7a694edc-3d02-5b46-9a84-721f774d250b} and ten
sibling pages, each carrying the status \emph{Proved}, 2026. The eleven page identifiers are
\texttt{7a694edc-3d02-5b46-9a84-721f774d250b}, \texttt{f67c436b-456f-51cb-bf8f-abe721f34a53},
\texttt{cf400d81-0d77-5cc4-91eb-21b62a89325e}, \texttt{50335080-2d73-510e-90b4-8705d4519093},
\texttt{f5c222f3-53eb-5af4-ac69-7ea3320d7056}, \texttt{2133597b-a9f0-5471-ac83-83af73f7e506},
\texttt{ff69cf6a-a5b2-5010-b4bc-877e79eae8f3}, \texttt{cf4f6329-6f78-570d-a2c3-29cf46f9b227},
\texttt{5da67e85-e694-5736-a16b-e6b3572c126c}, \texttt{8a22535d-50e6-5927-8558-5d213c31eb19} and
\texttt{fcb81c27-f292-5933-91c2-e6fbf401b0aa}; the two published definitions they use are
\texttt{0e9cbd17-5a02-59a5-b0e2-eb83188f58a9} and \texttt{c515749f-6460-567c-a290-b0c025f16584}.
A page is addressed by that identifier; a URL assembled from the declaration's name does not resolve.

\bibitem[Issue80]{Issue80} Pajo, P., \emph{A formalized Step Lemma whose conclusion does not expose the bound
its proof uses}, \url{https://github.com/anthropics/formal-math/issues/80}, 13 December 2026.

\end{thebibliography}
\end{document}